\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=23mm,top=22mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 3pt minus 3pt}%
 \setlength{\belowdisplayskip}{7pt plus 3pt minus 3pt}%
 \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}%
}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings}
\usepackage{xcolor,booktabs,array,tabularx,enumitem}

\numberwithin{equation}{section}
\definecolor{sea}{RGB}{0,93,110}
\definecolor{rust}{RGB}{160,59,19}
\usepackage[colorlinks=true,allcolors=sea,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\allowdisplaybreaks[2]
\author{Mingchang Liu}
\date{}
\title{A quadratic bound for conforming Delaunay triangulations}
\begin{document}
\maketitle
\begin{abstract}
Every straight-line plane graph on $n$ vertices with two-dimensional convex hull admits a conforming Delaunay triangulation with $O(n^2)$ vertices, matching the lower bound of Edelsbrunner and Tan. The construction adds points only on prescribed edges and uses $O(n^{3/2})$ per edge. Every Delaunay triangulation of the enlarged set conforms. The proof moves the centres of empty circles off the edges they certify. Requiring empty diameter disks instead can force $\Omega(n^2 2^{\log^* n})$ sites. If crossings are allowed, the sharp worst-case order for $m$ prescribed pairs is $\Theta((m+1)n+m^3)$.
\end{abstract}

\section{Introduction}
How many points must we add to a straight-line plane graph to make each
edge a chain of Delaunay edges? A point that protects one segment may
destroy an empty circle on a disjoint segment. We give bounds independent
of all angles and distances in the graph.

A straight-line plane graph has distinct vertices, possibly isolated,
and closed segments as edges. Edges meet only at common endpoints and
no vertex lies in the relative interior of an edge. A triangulation of
the convex hull \emph{conforms} if it contains all the given vertices and
subdivides every edge. We use ordinary Delaunay triangulations. Every
open circumdisk must be empty, irrespective of visibility. A
\emph{strict witness} for a segment is a closed disk with both endpoints
on its boundary and no other vertex in it.

\begin{theorem}\label{thm:main}
For every straight-line plane graph on $n$ vertices with two-dimensional
convex hull one can add $O(n^2)$ points
on its edges, with $O(n^{3/2})$ on each edge, so that each consecutive
subsegment has a strict witness. Every Delaunay triangulation of the resulting
set conforms. The new points may be taken rational for rational input.
\end{theorem}

Edelsbrunner and Tan \cite[Theorem~5.5]{ET} gave an $O(m^2n)$ bound
for $m\ge1$ edges and examples requiring $\Omega(mn)$ vertices.
Bishop \cite[Theorem~1.1]{B} obtained $O(n^{5/2})$ even for
nonobtuse triangulations. Theorem~\ref{thm:main} answers the Delaunay
part of Open Problem~1 in \cite[p.~775]{Hand} and Conjecture~13 in
\cite{plans}. It gives no comparable time or bit bound.
The freedom to use a chord matters even for disjoint segments.
Requiring empty diameter disks, nonobtuse triangles or coverage by
point Voronoi edges can cost $\Omega(n^2 2^{\log^* n})$ vertices or
sites (Appendix~\ref{sec:compare}). Allowing crossings instead gives
sharp order $\Theta((m+1)n+m^3)$ for at most $m$ prescribed pairs,
hence $\Theta(n^6)$ for all pairs (Appendix~\ref{sec:cross}).

\paragraph{Why quadratic size is necessary.}
In a Delaunay triangulation the piecewise affine interpolant $F$ of
squared norm is convex. Indeed the plane through the three lifted
vertices of each triangle lies below all other lifted vertices by
the empty disk condition. Likewise a strict witness exposes the
lifted segment, forcing it into every Delaunay triangulation.

Include the four corners of $[-2,2]^2$ in the input, so $F\le8$ there
even with extra vertices outside. If $P=v\pm(0,h)$ for a mesh vertex
$v\in[-1,1]^2$ and $0<h<1$, interpolate towards $v\pm(0,1)$. On a
prescribed segment with consecutive vertices $a,b$ enclosing $P$,
\begin{equation}\label{eq:transfer}
 |P-a|\,|P-b|=F(P)-|P|^2
 \le h(8-|v|^2\mp2v_2)-h^2\le 10h .
\end{equation}
Take $s$ points on $[-1,1]\times\{0\}$ spaced $1/s$ apart and $s$
horizontal edges spanning $[-1,1]$ at distinct heights $0<h<s^{-6}$.
For an axis point $v$ the middle bound in \eqref{eq:transfer} is
at most $8h$. Thus each edge needs a vertex within $\sqrt{8h}$
of each projection. These intervals are disjoint for large $s$.

\paragraph{Moving the centre.}
We follow Bishop's equal-radius propagation between
the sides of an isosceles corner \cite[\S\S4, 14]{B}. Joining
matching points by circular arcs in place of straight segments
preserves tangency across an edge (Figure~\ref{fig:corner}).
A family of arcs can return to its first edge with a shift far
smaller than its width. Copying even one point until it leaves
the family could then take arbitrarily many turns.

We stop after one circuit. The two copies of the starting edge need
agree only where they overlap. An empty disk cuts out a chord on each
nearby edge. Keeping these chords free of marks and adjusting the centre
separately on each edge gives strict witnesses. A gap can even disappear
as its chord shrinks to a point. This lets us join unrelated subdivisions
(Section~\ref{sec:windows}) at a cost controlled by the number of edges
meeting the disks (Section~\ref{sec:simple}). For repeated overlap we
move the gaps by exactly the return displacement, using three quadratic
functions to carry each gap through short arcs
(Sections~\ref{sec:pure} and~\ref{sec:pulses}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.02,font=\small,>=stealth]
\draw[gray,dashed] (0,0) circle (1);
\draw[sea,thick] (0,-.55) circle (1.14127);
\draw[gray] (0,0)--(0,-.55)--(1,0);
\draw[very thick] (-1,0)--(1,0);
\fill (-1,0) circle(1.6pt) node[left]{$a$};
\fill (1,0) circle(1.6pt) node[right]{$b$};
\fill[rust] (0,.75) circle(1.7pt) node[right]{$x$};
\fill[sea] (0,-.55) circle(1.3pt) node[left]{$c$};
\begin{scope}[xshift=2.25cm,yshift=-1.04cm]
\draw (0,0)--(2.05,0) (0,0)--(63:2.05);
\draw[rust,dashed] (1.36,0) circle (.34);
\foreach \r in {.52,1.02,1.7}{
\draw[sea,thick] (\r,0) arc(0:63:\r);
\fill (\r,0) circle(1.5pt) (63:\r) circle(1.5pt);}
\node[below] at (0,0) {$v$};
\node[below right] at (1.67,-.02) {$\lambda_v$};
\end{scope}
\begin{scope}[xshift=6.68cm,yshift=-.17cm]
\foreach \a in {45,90,135,180}{\draw[gray!65] (\a:.48)--(\a:1.19);}
\foreach \a in {225,270,315}{\draw[gray!65] (.15,0)++(\a:.63)--++(\a:.71);}
\foreach \r in {.48,.84,1.19}{
\draw[sea,thick] (\r,0) arc(0:180:\r) arc(180:360:{\r+.15});}
\draw[thick] (.48,0)--(1.49,0);
\draw[rust,very thick] (.48,0)--(.78,0) (1.19,0)--(1.49,0);
\draw[->] (1.64,.56) node[above]{$w$}--(1.35,.065);
\end{scope}
\begin{scope}[xshift=10.05cm,yshift=-.32cm]
\draw[sea,thick] (0,0) circle (.85) (2,0) circle (.85);
\draw[rust,thick] (1,0) circle (.56789);
\foreach \x/\i in {0/X,1/Z,2/Y}{\fill (\x,0) circle(1.5pt) node[below]{$\i$};}
\draw[gray,dashed] (.70,-1)--(.70,1) node[above,black]{$T_1$};
\draw[gray,dashed] (1.30,-1)--(1.30,1) node[above,black]{$T_2$};
\end{scope}
\end{tikzpicture}
\caption{From left to right, shifting the centre to $c$ excludes $x$,
and concentric arcs copy a gap and its diameter disk at a corner.
A return shifts the interval by $w$, leaving two exposed ends in red.
In the last panel the dashed lines
$T_1,T_2$ mark equal powers for consecutive circles centred at
$X,Z,Y$ in the symmetric case (Section~\ref{sec:pulses}).}\label{fig:corner}
\end{figure}

\section{Corner arcs and returns}\label{sec:return}
Complete the graph to a triangulation on the given vertices. We call its
triangles and edges \emph{coarse}. A \emph{bank} of an edge means one
of its incident triangles. Mark all coarse vertices. The construction of Theorem~\ref{thm:main}
puts all further marks on coarse edges. A gap joins consecutive marks
on one edge. Each mark is a vertex of the preliminary triangulation.

\begin{lemma}\label{lem:lift}
Suppose the marks lie on the coarse edges and include all coarse
vertices. For each gap choose a disk that witnesses it strictly against
the boundary marks of all its banks at once. Then every chosen disk
witnesses its gap strictly against all marks.
\end{lemma}
\begin{proof}
Take a Delaunay triangulation of the boundary marks in each coarse triangle.
The piecewise affine interpolant of squared norm is convex there. The plane
given by the witness of a common gap supports both interpolants along
the gap and is strictly below them elsewhere. Indeed, the difference of
squared norm and the plane is the power with respect to the disk.
It follows that the joined interpolant is convex along any generic line
segment, hence convex by continuity. Each supporting plane stays below it
globally. Equality elsewhere would give equality along a segment from
the middle of the gap, contradicting local strictness. This argument
also applies on the hull.
\end{proof}

The same argument works for a face-to-face subdivision of a convex
polygon into convex polygons, with all vertices marked. Interior marks
are allowed if each disk passes the test against \emph{all} marks in
each incident polygon. Include the interior marks in the local
triangulations. The lifted vertices still lie above the supporting
plane, with equality only at the two endpoints.

\subsection{Paths}
Mark all incircle contacts. In a coarse triangle $vuz$ the contact
distance from $v$ is $\lambda_v=(|vu|+|vz|-|uz|)/2$. The closed
disk of this radius at $v$ misses $uz$, by adding the two triangle
inequalities through any point of $uz$. They cannot both be equalities.
The three open disks are disjoint, since $\lambda_v+\lambda_u=|vu|$.
Call the part of each disk in the triangle a corner.

For a gap with radial coordinates $\alpha,\beta$ in the corner at $v$,
the power of a point of radius $r$ on the other leg with respect to its
diameter disk is
\begin{equation}\label{eq:power}
 (r-\alpha)(r-\beta)+r(\alpha+\beta)(1-\cos\theta),
\end{equation}
where $\theta$ is the corner angle. This is strictly positive unless
the point is a common endpoint or $\theta<\pi/2$ and $\alpha<r<\beta$.
In particular we can protect gaps by copying marks at equal radii in
acute corners.

The contacts on both banks split each edge into at most three open
\emph{atoms}, apart from their endpoints. A state specifies an atom
and the bank we enter. From a point of the atom in an acute corner
follow the circular arc about the vertex to the other leg, then cross
to the next bank. Stop at the hull, an atom endpoint or a nonacute
corner. We call the path regular between stops. These paths meet edges
orthogonally, continue with the same tangent and are reversible. A
word of states describes the same sequence of arcs for an open interval
of starting points. Indeed, each step acts on distance coordinates by an
affine isometry, and the atom conditions are interval conditions.

A return to the same state acts by translation, since a transverse unit
vector turning with the tangent comes back with its original direction.
For a nonzero translation choose transverse coordinate $t$ so that its
displacement $w$, called the pitch, is positive. On a parameter interval
of width $W$ the successive crossings, called \emph{sections}, are
\[
 p_i(t)=p_i(0)+tu_i,\quad 0\le i\le k,\qquad p_k(t)=p_0(t+w)
 \quad(0\le t\le W),
\]
where we extend $p_0$ affinely. We allow reflection of the plane so
that the forward tangent is $n_i=Ju_i$ with $J$ rotation by $\pi/2$.
Step $i$ joins sections $i-1$ and $i$ by an arc of angle $\theta_i$
and radius $r_i(t)=r_i(0)\pm t$. Their sweep is called a strip.

The next selection argument adapts Bishop's widest-first choice
of return regions \cite[Lemma~8.8]{B}. We keep track of direction
and of the number of visits to each individual edge.

\begin{lemma}\label{lem:select}
One can select $O(n)$ strips of nonzero pitch, each of $O(n)$ steps
with $O(1)$ visits to each edge. The open strips, including their
internal sections, are embedded and disjoint and avoid the end sections
and boundary paths. The radii are positive even on the boundary.
A regular path avoiding all the closed sections stops or repeats
literally within $O(n)$ steps, with $O(1)$ visits to any fixed edge.
\end{lemma}

\begin{proof}
Consider all return words with no directed repetition except at their
ends. There are finitely many. They have length at most the number
$D=O(n)$ of states and at most $d+1$ occurrences of a fixed edge
having $d=O(1)$ states. A return of zero pitch closes a literal period.
For each other word take its maximal open interval $I=(a,b)$ of validity.

An intermediate visit to the starting atom can only be in reverse,
at $H(t)=c-t$. Equality to $t$ or $t+w$ would give a regular path
coinciding with its reversal by uniqueness, hence opposite tangents at
its midpoint. Thus the order is fixed on $I$. In the middle case
$t<H(t)<t+w$ one has $2b\le c\le2a+w$, so
$H(I)\subset[b,a+w]$. In the other cases $H(I)$ lies below $I$ or
above $I+w$. No internal section meets the open end intervals.

If two interior visits overlap, follow the common path in both directions
to its consecutive hits of $I\cup(I+w)$. With the same direction this
identifies the starting point and the visit. With opposite directions
we would have $t_1=t_2+w$ and $t_2=t_1+w$. Overlap inside a triangle
would likewise give overlapping visits, since open corners are disjoint
and arcs in one corner are concentric. This proves embedding. An open
strip also avoids its limiting boundary paths by local openness and
injectivity. A zero limiting radius would put that visit at a vertex.
All the adjacent pivots would then have to be this vertex, successively
in both directions, since a different corner cannot reach the far
endpoint of its leg. This contradicts positive pitch.

At a limiting parameter some visit reaches an atom endpoint, by
maximality. Record one such endpoint, its bank and the side from which
it is reached on the edge. For each of the $O(n)$ records retain a
widest representative. Its interval at that visit contains every
discarded interval with the same record. Thus a path through a discarded
word also follows its representative, provided it can be continued
far enough on both sides of the recorded visit.

At each round measure the widths of the surviving intervals
\emph{after} all earlier cuts. Fix a widest one, with both boundary
paths, permanently. From each other interval remove every parameter
for which a visit meets a closed physical section of the new strip.
Each forbidden interval before clipping is closed and at least as
wide as the interval being trimmed, since both visit maps have
unit speed. Hence it can remove only a prefix, a suffix or the whole
interval. Their union leaves at most one open interval. In particular
every removed parameter, even one meeting just a section endpoint,
has a hit that survives all later rounds. The new open sweeps avoid
the old closed sweeps by the concentric-arc argument. An old open
sweep cannot meet a new limiting path in its interior, by openness.

In a regular path of length $10(D+1)$ choose a closest pair of equal
states among $D+1$ central visits. Its word has no other directed
repetition. There is room on either side of the recorded visit to
follow its representative for at most $D$ steps. Thus a nonzero pitch
forces a selected hit. For the bound on a fixed edge take $d+1$
successive visits to it, with $2d+4$ spare visits to it at either
end. Among \emph{all} states between the first and last chosen visits
take a closest repeated pair, which exists by repetition on that
edge. Its representative fits again. Indeed uniqueness forces the
continuation as long as the two paths overlap. If the representative
ran past either end of the given path, it would already contain all
the spare visits there, more than its $d+1$ possible visits to the
edge. A zero pitch gives a literal period in either argument.
\end{proof}

The continuous angle of the tangent in a positive return has range at
least $\pi$. Otherwise some linear projection would increase strictly.
It separates the endpoints and is thus injective on their supporting
line. All intermediate hits of that line lie between the two endpoints,
on the starting atom. Crossings there are orthogonal and would have
the same sign, which is impossible at consecutive crossings.

Split a selected width $U=Nw+r$, $0\le r<w$, at $Nw$, ignoring empty
parts. We call a strip of width $W\le w$ \emph{simple} and one of width
$W=Nw$ with $N\ge2$ \emph{pure}. The latter has two overlapping end
sections. We must read their lists from a single subdivision of
$[0,W+w]$. Only the two intervals $[0,w]$ and $[W,W+w]$, called the
lips, face the exterior.

On the overlap $p_0(t)=p_k(t-w)$ for $w\le t\le W$. Thus the same
physical mark has final coordinate $t-w$.
\begin{center}
\begin{tabular}{@{}lll@{}}
Return & End intervals & Required displacement\\ \hline
Simple, $W\le w$ & disjoint interiors & independent lists\\
Pure, $W=Nw$ & overlap of length $W-w$ & $-w$ on the overlap
\end{tabular}
\end{center}

\section{Joining two subdivisions}\label{sec:windows}
We choose the cuts and compulsory marks first, copy exterior requests
to the exposed ends, then fill the strips with the end lists fixed.
Each list on a section contains its two endpoints. We first specify any
compulsory marks, or guards, on the ends of a strip. After $S$ further
requests there we must fill the internal sections, leaving the ends
unchanged. Here we test the witnesses against the banks occupied by
the strip. Section~\ref{sec:finish} will account for the other
bank at an exposed end. Each end gap must work with its diameter disk.
At an internal
section a single disk must work on both banks. The cost counts marks
with multiplicity over sections. We can work separately on closed
parameter intervals with marked endpoints, including either parameter half
$[0,W/2]$ or $[W/2,W]$. Adjacent pieces share the endpoint tracks.

\subsection{Keeping a chord empty}
A disk assigned to a section reserves its open chord as a gap. We record
both chord endpoints and omit all marks strictly between them.
For a disk on one section to work in an adjacent sector, it suffices
to check the marks of the paired section and to keep the two bounding
arcs of the sector out of the open disk. Indeed, the segment from an
interior point of the chord to any other boundary point of the triangle
in the closed disk would lie in the open disk except possibly at the
far end. To reach the third side or a point beyond the paired interval
it would have to cross a bounding arc first. The endpoint cases on
the paired section are tested directly. The chord itself excludes all
other marks on its line.

We often start with a diameter disk on a \emph{virtual section}, a
radial segment at an intermediate angle. Let $P$ denote its power,
$m$ its midpoint parameter and $b$ its radius. At real section $i$
use the power
\begin{equation}\label{eq:blend}
 fP+(1-f)H_i,\qquad H_i(x)=|x-p_i(m)|^2-b^2,\qquad 0<f<1.
\end{equation}
A convex combination of circle powers is a monic quadratic in
distance from a centre, so whenever its restriction is negative it
defines an open disk. Use the same $f$ on consecutive sections.
On the adjacent section $j$ in step $\ell$,
\[
 H_i(p_j(t))-H_j(p_j(t))
 =2r_\ell(t)r_\ell(m)(1-\cos\theta_\ell)>0.
\]
Thus a mark outside the open chord there is strictly outside the
disk assigned here. This small change allows us to use closed-disk
exclusion even if a circle originally passed through four marks.

\begin{lemma}[Two cuts]\label{lem:window}
On a parameter half, measure progress by arclength on the adjacent
boundary path. If an interval of progress (a window) of length $H>0$ contains $m_0$ internal
sections, put $B=1+W/H$. We can join the lists on this half with
$O(B)$ guards at cost
\[
 O\big(k(B+S)+m_0^2 B\big),\qquad
 O(B+S+m_0B)\quad\text{on any one section}.
\]
For an interval of width $V$ within that half one can replace $W$ by
$V$ in $B$.
\end{lemma}
\begin{proof}
Take the chosen boundary to be $t=0$. At every step $r_i(t)\ge r_i(0)/2$
on this half. Writing $s$ for progress and $dl$ for Euclidean length,
the polar metric $dl^2=dt^2+r_i(t)^2\,d\phi^2$ gives
$|dt|\le dl$ and $|ds|\le2dl$. Divide the interval into pieces of
width at most $H/1000$, marking the cuts on all sections. In each
piece denote the two end lists by $X,Y$. Choose two virtual sections
$A,D$ at fractions in $(1/8,1/4)$ and $(3/4,7/8)$ of the window,
avoiding real sections. Copy $X$ to $A$ and $Y$ to $D$.

For a gap of length $g$ on either virtual section, its open diameter
disk stays within the gap in parameter and within $g$ of that section
in progress. To see this, follow a straight segment of length less
than $g/2$ from its centre up to the first possible exit. The metric
bounds rule out exit. They apply across real sections by splitting
the segment there. The open strip is embedded, and by compactness
its boundary can come only from the sides of its parameter rectangle.
At equality, reaching an endpoint parameter within distance $g/2$
requires purely radial motion, which stays on the virtual section.
Consequently the closed disk on every real section is strictly inside
the gap in parameter and within progress $g$ whenever it meets that
section. The progress assertion follows also by approaching along
radii of the disk. The margins exclude the ends of the window.

On the real sections between $A$ and $D$ reserve the chords of
\eqref{eq:blend} for both families. By compactness we may take $f$
close enough to one that the chords remain within their parameter gaps
and within progress $2g$ of their respective cuts. Thus they are
disjoint. The two boundary arcs of each parameter piece avoid the
open disks by the first-exit argument and the diameter test for $H_i$.
Collect every chord endpoint parameter, together with $X\cup Y$, in
one list. On each intervening section install this list except inside
its reserved chords. Before $A$ use just $X$ and after $D$ just $Y$.

Every unreserved middle gap is a gap of the common list, since a
deletion stops at two installed endpoints. Every opposing mark comes
from this list or a subset of it. Its diameter disk works
by \eqref{eq:power}. Chords are protected against each other by
\eqref{eq:blend}. Across $A$, the earlier list has no mark inside
the corresponding parameter gap. The virtual disk excludes those
marks and the stationary term gives strict exclusion. On the earlier
section the progress distance from $D$ exceeds every $2g$, so the
far family's power is strictly positive there and remains so for $f$
near one. Conversely, if a mark opposite an earlier diameter gap had
nonpositive power, its parameter would be interior to the gap.
The smaller angular offset at $A$ would give strictly negative virtual
power. Its stationary power on its own section would be negative
as well, so it could not be a mark. If both cuts are in one sector,
the same comparison contradicts the progress bound at the far
section. The argument at $D$ is identical.

Finally choose each cut uniformly on its allowed interval. For each
real section the probability of lying within $2g$ of the cut is
$O(g/H)$. Summing gap lengths on each end gives an expected
$O(m_0 B)$ chord endpoints. Choose cuts achieving this bound before
choosing $f$. Only the $m_0$ sections in the window can incur the
extra cost of their common list.
\end{proof}

\begin{lemma}[Two turns]\label{lem:angle}
If the tangent has angular range at least $\pi$ in $p$ consecutive
steps, the cost is $O((k+p^2)(1+S))$ and $O((1+p)(1+S))$ on any
section, with no guards besides the endpoints. On a parameter half
it suffices to have range $\pi-\delta$, $0<\delta<1/10$, if the
reference boundary also has a window of length $c\delta^2W$ containing
$m_0$ internal sections, for fixed $c>0$. The extra costs are $O(m_0^2)$
and $O(m_0)$, respectively, with $O_c(1)$ guards.
\end{lemma}
\begin{proof}
In a continuous lift of the angle take two successive quadrant
traversals. Between the last hit of the initial direction before the
first hit of the final direction the tangent stays in the quadrant.
Follow the first traversal from the left and the second in reverse
from the right. Either may begin or end inside a step.

Copy each list unchanged until its traversal begins. For a gap of
length $2b$ with midpoint parameter $m$, take $P$ from its diameter
there. On every fixed-parameter path $P$ is nondecreasing throughout
the traversal. Indeed, the vector from the initial centre to $p(t)$
at the current angle is the displacement of the midpoint plus a vector
perpendicular to the current tangent. The displacement has nonnegative
dot product with this tangent since all intervening tangents lie in
one quadrant. Thus the reserved chords for \eqref{eq:blend} are nested
in parameter, since the stationary restriction is $(t-m)^2-b^2$.

The displacement of the midpoint projected on the terminal tangent at
angle $\phi_*$ is
\[
 \int r_i(m)\cos(\phi_*-\phi)\,|d\phi|
 > b\left|\int\cos(\phi_*-\phi)\,d\phi\right|=b .
\]
Indeed $r_i$ has slope $\pm1$ and is positive at both $m-b$ and
$m+b$, so $r_i(m)-b>0$. Arclength uses $|d\phi|$ even if the turn
reverses, and the signed integral depends only on the two directions.
Consequently the whole terminal line misses the closed disk. The rest of the same
step stays on its far side since the step is acute. The clearance
persists for $f$ close enough to one.

Use the common list of initial parameters and actual chord endpoints
between the two starts, again deleting only the open chords currently
reserved. No two opposing chords coexist. The starting comparison of
Lemma~\ref{lem:window} applies unchanged, since moving backwards in
the starting sector increases the diameter power at each parameter.
At the terminal cut we have strict clearance even if the opposing
traversal ends in the same sector. The bounding arcs stay outside
by nestedness and these same comparisons. There are $O(p(1+S))$
additional values to copy on $O(p)$ sections.

For the shortened turn measure $t$ inwards from the reference boundary.
Use a fixed grid of spacing at most $dW$ and mark $t_*=2dW\delta^2$,
where $d>0$ is small compared with $c$. On $[t_*,W/2]$ use one
quadrant and one turn of $\pi/2-\delta$. Now $r_i(m)>m$ and
$m\ge b+t_*$ with $2b\le dW$. Thus
$(m-b)/m\ge t_*/(b+t_*)\ge4\delta^2/(1+4\delta^2)\ge1-\cos\delta$,
so $m\cos\delta\ge b$.
The projection is still strictly greater than $b$. On $[0,t_*]$
apply Lemma~\ref{lem:window} with $V=t_*$. Its guard count is bounded
and its quadratic term is independent of the lists.
\end{proof}

\section{The total cost of simple returns}\label{sec:simple}

In a simple return $w\ge W$, so the two intervals on the returning
edge have disjoint interiors. We call this edge the gate.

\begin{proposition}\label{prop:simple}
Consider $O(n)$ simple returns with embedded, pairwise disjoint open
sweeps, each visiting any one coarse edge a bounded number of times.
One can prescribe $O(n)$ end marks in total so that any $O(n)$ further
end requests can be met with $O(n^2)$ marks, with $O(n^{3/2})$ on
any one coarse edge. No further end marks are required. The witnesses
are strict, with diameter disks at the ends.
\end{proposition}

A window carrying few crossings gives an inexpensive way to meet
two different end lists. The difficulty is that many long edges may
cross a small neighbourhood with very few vertices. We shall see that
either these edges supply an angular turn, or they force the path to
follow a circle approximately. In the latter case the translation on
the gate measures the departure from circular motion. We use it to
find a window whose cost can be summed over all scales.

\subsection{Counting at different scales}

Give each coarse vertex $v$ mass $m(v)=1+\deg v$, so the total mass is
$O(n)$. In a nested grid of half-open squares let $M_Q$ be the mass of
$Q$. In every occupied square fix a child of greatest mass and call
it heavy. Write $Q^{(h)}$ for the square reached after $h$ heavy steps,
choosing arbitrarily in empty squares. For $M_Q>0$ the infinite chain
eventually contains a unique vertex $o=o_Q$.

\begin{lemma}\label{lem:mass}
Nine nested dyadic grids suffice to contain any closed ball of radius
$r>0$ in a square of side comparable to $r$. In each grid, for $h\ge1$,
\[
 \sum_Q M_Q\bigl(M_Q-M_{Q^{(h)}}\bigr)=O(hn^2).
\]
\end{lemma}
\begin{proof}
At side $2^i$ take the offsets $0,\pm(-1)^i2^i/3$ independently on
the two axes, keeping the choices fixed across scales. The grids are
nested since the change of offset at the next scale is an integral
multiple of the smaller side. With $6r<2^i\le12r$ each projection
of the ball misses the boundaries of at least one choice.

Charge $M_Q$ per unit of mass in $Q\setminus Q^{(h)}$. For a fixed unit
group its containing squares by scale modulo $h$. After each charge the
next smaller square in that class has at most half the previous mass,
since the unit took a nonheavy step. Thus the charges per class sum
to $O(n)$ per unit.
\end{proof}

Fix a large constant integer $h_0$ and write
\[
 D=Q^{(h_0)},\qquad
 P_j=M_Q-M_{Q^{(h_0+j)}}\quad(j\ge0).
\]
The following variant also applies to returns with overlapping ends.

\begin{lemma}\label{lem:discount}
Let $R_Q$ be the side of $Q$. For $b>0$,
\[
 \sum_{Q:M_Q\ge b}
 \min\left\{b,\ P_0+\sum_{v\in Q}m(v)\frac{|v-o_Q|}{R_Q}\right\}
 =O_{h_0}(n).
\]
The bound holds with any comparable scale in place of $R_Q$.
\end{lemma}
\begin{proof}
Partition the mass off the heavy chain of $Q$ by the first nonheavy
child it enters. A child of mass $t$ at depth $i+1$ contributes at most
$C2^{-i}t$ before truncation, since it shares a depth-$i$ square with
$o_Q$, and it counts towards $P_0$ only for $i<h_0$. Truncate each
contribution separately. A fixed child has at most one ancestor at
each depth. Using $\min(x,y)\le\min(y,\sqrt{xy})$, its charge
per unit over all ancestors is at most
\[
 \sum_{i\ge0}\min\{b/t,C2^{-i}\}\lesssim \min\{1,\sqrt{b/t}\}.
\]
Along a unit's chain, nonheavy steps at least halve the mass.
Thus charges with $t\ge b$ sum geometrically. Only the first step
below $b$ can contribute. After it all starting squares on that
chain have mass below $b$.
\end{proof}

\subsection{Two geometric observations}

A hit on a coarse edge is perpendicular. Its two \emph{reaches} are
the distances along the edge to the two vertices. We call an edge
a \emph{through edge} of a ball if it crosses the ball and has both
vertices outside. Its entire chord in the ball is then physical.

\begin{lemma}\label{lem:crosscut}
Suppose the through edges under consideration all meet the concentric
ball of radius $r$ in a ball of radius $\rho\ge10r$. Their chords cut
the large ball into linearly ordered regions. Along a path in that
ball, consecutive crossings of the chords in opposite senses must
be on the same edge.
For two hits at distance at most $\ell$ whose reaches are all at least
$d\ge 30\ell$, joined by a path of length at most $\ell$ with no other
hit on either edge, either the edge repeats with opposite orientations
or the oriented transverse directions differ by $O(\ell/d)$.
\end{lemma}
\begin{proof}
The sine of the angle between two distinct lines is at most
$2r/(\rho-r)$, since otherwise they intersect inside the large ball.
A diameter perpendicular to the first chord therefore meets all the
chords. They are disjoint, so the order along the diameter gives the
order of the regions. Reversing a transition between regions crosses
the same chord back. For the last assertion take the ball of radius
$d/2$ about the first hit, using just the two edges. The arc lies in
the smaller ball of radius $\ell$. Distinct chords are crossed in the
same sense, which resolves the angle modulo $\pi$.
\end{proof}

\begin{lemma}\label{lem:winding}
Consider a path in an embedded return strip, possibly a boundary
limit. Let a subarc stay at distance between $cR$ and $CR$ from
$o$, with endpoints on coarse edges reaching the disk of
radius $\epsilon R$ about $o$, where $4\epsilon<c$. Its change of
argument about $o$ is bounded in absolute value by a constant depending
only on the visit bound. If the unit transverse direction stays within
$\pi/3$ of the radial direction, or throughout within $\pi/3$ of its
negative, the subarc has length $O_C(R)$.
\end{lemma}
\begin{proof}
Use an interior path, so the arc is simple. Follow its end edges
inwards to a circle about $o$ of radius between $2\epsilon R$ and
$3\epsilon R$ avoiding all vertices, and join the cuts along the
circle. For two hits on the same edge on the same side of the disk
join them directly along the edge. The circular part misses the
path, and the straight parts meet it only at the boundedly many
visits to the two edges. At each repeated point split the closed
walk into two closed walks in the inherited orientations. Repeating
gives boundedly many simple loops, since there are no common
subarcs. This uses no crossing assumption at a contact. Argument
increments add, each loop contributes at most $2\pi$ in absolute
value, and the closing pieces have bounded argument change.
The bound passes to a boundary path by continuity, with the same end visits
and the positive clearance from the small circle. In the stated cone
the argument is monotone with speed at least $1/(2CR)$ in arclength,
which proves the length bound.
\end{proof}

\subsection{A grid for dispersed vertices}
The square of the step length measures the displacement that a
diameter disk permits, as in Bishop's angle estimates
\cite[\S15]{B}. Here we distribute that displacement over a grid.

We work on either parameter half, measuring $t$ inwards from the
corresponding boundary. Write $\gamma(s)$ for that boundary path in
arclength $0\le s\le L$, $u(s)$ for the transverse direction and
$n(s)=Ju(s)=\gamma'(s)$, reflecting coordinates if necessary. The
fields agree at the two ends. Put $R=\operatorname{diam}\gamma$ and
$x=W/R$. Then $W\le w\le R\le L$.

\begin{lemma}\label{lem:grid}
A grid of $O(1+x\sqrt n)$ compulsory values on the half suffices to
meet any $S$ further end requests with $O(1+x\sqrt n+S)$ marks on
each section, using strict diameter witnesses.
\end{lemma}
\begin{proof}
On every section keep the same equally spaced grid of mesh at most
$d=cR/\sqrt n$, including both endpoints. Join each request to a nearest grid point at the
other end. If $h_i$ is the boundary length of step $i$, distribute
the displacement in proportion to $h_i^2$. Each value therefore has
a partner across step $i$ within $d h_i^2/\sum_j h_j^2$ in parameter,
in either direction. In a gap of width at most $d$ a possible
intruder has parameter inside the gap. Its partner lies outside the
open gap. Thus the negative part of the radial product in the
diameter test is at most
\[
 d^2 h_i^2/\sum_j h_j^2 < h_i^2/\pi^2,
\]
since $\sum_j h_j^2\ge R^2/k$ and $k=O(n)$. The angular term is at
least $h_i^2/\pi^2$, by $1-\cos\theta\ge2\theta^2/\pi^2$ and the
half-radius bound. Choosing $c$ small gives strict clearance even
when partners coalesce or change order.
\end{proof}

\subsection{Reduction to a nearly circular path}

\noindent\textit{Proof of Proposition~\ref{prop:simple}.}
Fix a large absolute $K$. Choose a square $Q$ of side comparable to
$R$ containing the ball of radius $4KR$ about $y=\gamma(0)$, by
Lemma~\ref{lem:mass}. It contains the entire half. The swept area
is at least $WL/4$, since every radius on the half is at least half
its boundary value. Consequently, writing $M=M_Q$,
\begin{equation}\label{eq:simple-area}
 \sum_{\text{halves assigned to }Q} x=O(1),\qquad
 \sum_Q M_Q P_j=O((1+j)n^2).
\end{equation}
The second estimate is Lemma~\ref{lem:mass} at depth $h_0+j$. Choose
$h_0$ large enough that $D$ has diameter at most $\epsilon R$ for a
small fixed $\epsilon>0$. If $P_0\ge\sqrt n$, use Lemma~\ref{lem:grid}.
The sum of $x\sqrt n$ over these halves is $O(n)$ by
\eqref{eq:simple-area} and Lemma~\ref{lem:discount} with $b=\sqrt n$.

Assume henceforth that $P_0<\sqrt n$. If $M>0$ and $\overline D$
meets the ball of radius $KR$ about $y$, take $\overline D$ as the
core and the ball of radius $4KR$ as the local ball. Otherwise take
the core empty and use the ball of radius $KR$. All balls here are
centred at $y$. Call a crossed edge \emph{long} if it is through
the local ball or joins the core to a vertex outside the local ball.
Except for edges wholly in the core, all remaining hits have a vertex
of their edge counted by $P_0$. Call these hits \emph{light}.
There are $O(P_0)$ of them by the degree weights and the visit bound.

A portion with only light internal hits and length at least $aW$, for
a small fixed $a>0$, gives the required construction on this half by
Lemma~\ref{lem:window}. Its cost is $O(n(1+S))$ with $O(1)$ compulsory
marks and $O((1+\sqrt n)(1+S))$ marks per section. The same bounds hold
by Lemma~\ref{lem:angle} if such a portion spans angle $\pi$. Here and
below angle range means the range of a continuous lift. We may exclude
these alternatives. On a portion of length $\ell$ the negative variation
of the angle is at most $\ell/W$, since each negative turn has boundary
radius at least $W$.

\paragraph{Through edges missing the core.}
Join the two ends along the gate for purposes of ordering crossings.
The join cannot cross any different through edge. If the gate itself
is through, its two end visits count as a single cyclic crossing.
Suppose a through edge misses the core. Follow an excursion to the
side away from the core, using either side for an empty core. No edge
to the core can be hit strictly on that side, since its segment to
the core would cross the through edge inside the local ball. The
excursion begins and ends with opposite transitions. Somewhere in it
two consecutive through hits have opposite senses, hence lie on the
same edge by Lemma~\ref{lem:crosscut}. Only light hits intervene.
An unbroken portion between them spans angle $\pi$.

If the join interrupts this portion, the two remaining arms have
lengths less than $aW$. At one gate endpoint both reaches are at least $W$,
since the intervals of width $W$ are shifted by $w\ge W$. Let $h$ be
the length of its arm. The through line at the other end of this arm
makes angle $O(h/W)$ modulo $\pi$ with the gate, since otherwise their
intersection lies strictly within both available reaches. As the two
through orientations are opposite and the gate orientations agree,
one arm spans at least $\pi-O(h/W)$. A positive deficit $\delta$
thus leaves $h\gtrsim\delta W\gtrsim\delta^2W$ for the residual
window of Lemma~\ref{lem:angle}, even if the same arm is used twice.
Both arms have $O(1+\sqrt n)$ steps, giving the preceding bounds.

We can now assume every through edge meets the core. If the core is
empty, the whole path is light and $L\ge W$. Otherwise every long edge
comes within $\epsilon R$ of $o=o_Q$ along the edge itself.

\paragraph{An annulus about the core.}
On any connected portion at distance at least $R/8$ from $o$, all long
hits have both reaches $\gtrsim R$. Indeed each endpoint of a long
edge is in the core or outside the local ball. There are no hits on
edges wholly in the core. Each interval between consecutive long hits
has length $\ell<aW$, as does each remaining end piece. By
Lemma~\ref{lem:crosscut} repeated hits on the same edge would give a
half-turn. For distinct edges the oriented directions differ by
$O(\ell/R)$. The lift cannot wrap, since that too would give a
half-turn. Its total variation is therefore at most
$C\ell/R+2\ell/W$.

At a long hit the transverse direction is radial to within
$O(\epsilon)$ modulo $\pi$, and the argument about $o$ varies by at
most $8\ell/R$ on the interval. Thus between the first and last long
hits one radial sign holds throughout, to within $O(\epsilon+a)$.
By Lemma~\ref{lem:winding} this part has length $O_K(R)$, since
$|\gamma-o|\le (K+2)R$. Its radial speed is $O(\epsilon+a)$.
There is a point at distance at least $R/2$ from $o$ by the diameter.
A first drop from there to $R/8$ would allow radial change at most
$C_K(\epsilon+a)R+2aW$, including the two end pieces. This is
impossible for $\epsilon,a$ sufficiently small after fixing $K$.

The whole path is therefore in this annulus. Denote by $A,B$ the
arclengths at the first and last long hits. We have
\[
 B-A\asymp R,\qquad A,\ L-B<aW .
\]
Indeed $L\ge R$ and each end piece has only light hits. Define
\[
 q=(\gamma-o)\cdot u,\qquad z=(\gamma-o)\cdot n .
\]
At a real hit $|z|$ is the distance from $o$ to the supporting line.
Let $Z$ interpolate the values of $z$ linearly in arclength at the
long hits on $[A,B]$. It is $C_K$-Lipschitz, by the angle estimate
$O(\ell/R)$ and the position change at most $\ell$.

As before, the gate endpoint having both reaches at least $W$ is
joined by an arm of length $h<aW$ to a long hit. The lines differ in
angle modulo $\pi$ by $O(h/W)$, using the two reaches $\gtrsim R$
at the long hit. Thus the gate line comes within $O_K((\epsilon+a)R)$
of $o$. In particular
\[
 z(0)=z(L),\qquad |q(0)|,\ |q(L)|\gtrsim R .
\]
We distinguish the signs of the last two projections.

\subsection{Equal signs}

The derivative of $|\gamma-o|^2/2$ is $z$. Its total change has
absolute value $w|q(0)+q(L)|/2\gtrsim WR$. The two omitted arms
cost $O_K(aWR)$, so
\begin{equation}\label{eq:simple-integral}
 \left|\int_A^B z(s)\,ds\right|\gtrsim WR .
\end{equation}

\paragraph{A first choice of window.}
There is an interval of length $\gtrsim R$ with no internal through
hit. If through edges occur, take consecutive opposite crossings in
cyclic order. Such a pair exists because the order of the regions is
linear and the walk is closed. They lie on the same edge. Their
positions are separated by $\gtrsim R$, since the signs of $q$ on
$[A,B]$ agree and the oriented directions on that edge are opposite.
If the join interrupts the interval, the two real pieces cannot both
have length $<\eta R$ for a sufficiently small constant $\eta$.
Indeed the gate endpoints would then have opposite projections of
size $\gtrsim R$ relative to $o$ on the common through axis. Their
difference is along the gate, with perpendicular component at most
$2\eta R$, so the projections on the gate would also have opposite
signs. This proves the assertion, also when a crossing is at the join.

There are $O(M)$ internal hits in this interval since each has a local
vertex. Taking a least populated subinterval among disjoint windows
of length comparable to a small multiple of $W$ gives $O(1+Mx)$
internal hits. Lemma~\ref{lem:window} gives extra cost $O(1+M^2x^2)$
above $O(n(1+S))$.

\paragraph{Controlling the interpolation error.}
Write $e_i$ for the full edge at hit $i$, and $s_i$ for its arclength
parameter. For consecutive long hits bounding $I$ put $\ell_I=|I|$ and
\[
 d_I=\min\bigl(\{R\}\cup\{|e_i|:s_i\in I^\circ\}\bigr),
 \qquad T=1+\sum_{i\ \mathrm{light}}\frac{W}{|e_i|}.
\]
The sum of $T$ over the family is $O(n)$. Each occurrence uses an
actual interval of length $W$ on $e_i$, and disjoint open sweeps on
either incident side give disjoint open intervals there. Count both
sides and both halves. If some $\ell_I\ge\eta W/T$, use
Lemma~\ref{lem:window} there. With $O(\sqrt n)$ internal hits this
takes $O(T)$ compulsory marks and $O(n(T+S))$ marks in total.

Otherwise each $\ell_I<\eta W/T$. The directions on $I$ lie in a
cone of aperture less than $\pi/3$. For two hits in order, let
$v$ be their position difference (later minus earlier), and
$\beta$ their signed turn. If $\beta>0$, their lines meet on the
rays in directions $-u_1,-u_2$ at distances
\[
 \frac{v\cdot n_2}{\sin\beta},\qquad
 \frac{v\cdot n_1}{\sin\beta}.
\]
Both numerators are positive by the cone condition. Thus two
reaches of length at least $d$ in those directions force
$\beta\lesssim\ell_I/d$ by nonintersection. Reaches in the positive
directions give the corresponding lower bound on negative turns.

Each internal hit has one reach at least $d_I/2$. Compare it in turn
with the first and last hits, whose reaches are $\gtrsim R$ in both
directions. We obtain two upper bounds on the successive signed turns,
or two lower bounds. Their sum is $O(\ell_I/R)$, so either pair of
bounds controls the absolute discrepancy by $O(\ell_I/d_I)$. The same
holds throughout each intervening sector by monotonicity there. Hence
\[
 \int_I |z-Z|\,ds\lesssim R\ell_I^2/d_I .
\]
For $d_I=R$ the sum of $\ell_I^2/d_I$ is $O(\eta W/T)$ since
$B-A=O(R)$. Otherwise charge a shortest internal edge to get
\[
 \sum_{I:d_I<R}\frac{\ell_I^2}{d_I}
 \le (\eta W/T)^2\sum_{i\ \mathrm{light}}\frac{1}{|e_i|}
 \le \eta^2 W/T .
\]
Taking $\eta$ small, \eqref{eq:simple-integral} gives
$\int_A^B |Z|\,ds\gtrsim WR$.

\paragraph{Choosing a level.}
Discard $|Z|\le cW$ for a sufficiently small fixed $c$. Grouping the
rest in dyadic ranges $H_j\le |Z|<2H_j$, $H_j=2^{-j}R$, gives some
$j\ge0$ with
\[
 H_j\gtrsim W,\qquad
 H_j\,|\{s:|Z(s)|\ge H_j\}|\gtrsim WR/(1+j)^2,
\]
since $|Z|\le\epsilon R$ and $\sum_j(1+j)^{-2}<\infty$.
The square $Q^{(h_0+j)}$ has diameter at most $\epsilon H_j$.

Suppose some through hit has $|z|\ge H_j/2$. Among the crossed
through lines choose one farthest from $o$, at distance $s_*>0$.
All their perpendicular feet from $o$ lie in the local ball, since
$o$ lies in the core and each distance is at most $\epsilon R$.
Each foot is on the near side of the chosen line or on it.
Disjointness of the complete chords therefore puts no other crossed
through line on its far side. A far-side excursion returns to that
line with opposite orientation and has no intervening through hit.
Nor can an edge met there have a vertex in $Q^{(h_0+j)}$, since
its segment to that square would cross the chosen chord. As in the
first choice of window we obtain a real interval of length $\gtrsim R$,
now with $O(P_j)$ internal hits. The extra cost is
$O(1+P_j^2x^2)=O(1+M P_j x2^{-j})$, since $x\lesssim 2^{-j}$.

Otherwise partition $[A,B]$ into equal windows of length comparable
to a sufficiently small multiple of $W$. On every window meeting
$\{|Z|\ge H_j\}$ we have $|Z|\ge H_j/2$ by Lipschitz continuity.
There is no through hit there. Every long hit has a local vertex
outside $Q^{(h_0+j)}$ by its line distance. Light hits are already
counted by $P_j$. These windows therefore have $O(P_j)$ hits in all
and total length $\gtrsim WR/(H_j(1+j)^2)$. One has at most
$C P_j(1+j)^2 2^{-j}$ internal hits. Use the better of this window
and the first choice. After removing the constant terms, bound
the smaller of the two costs by their geometric mean. In both
cases the extra cost is
\begin{equation}\label{eq:simple-level}
 O\bigl(1+M P_j x(1+j)^2 2^{-j}\bigr).
\end{equation}

\subsection{Opposite signs}

Now $u(A)$ and $u(B)$ are nearly opposite. Indeed the two end
positions relative to $o$ have nearly opposite radial directions,
the arms are short, and the radial sign on $[A,B]$ is constant.
Write $H=A+L-B$ for the total arm length. On the arm from the
gate endpoint with both reaches at least $W$, the long direction is
within $O(h/W)$ of the gate direction or its negative. The negative
choice gives the almost half-turn construction using the same arm
for residual progress, as before. In the positive case the other arm
spans angle $\pi-\delta$ with $0<\delta<1/10$. If
$\delta\le C_0 H/W$ for a sufficiently large fixed $C_0$, the longer
arm gives the required residual window. Otherwise
\begin{equation}\label{eq:simple-opposite}
 |z(A)+z(B)|\gtrsim\delta R .
\end{equation}
To see this, the net turn on the reversing arm differs from its
range by at most twice the negative variation, at most $2H/W$.
Thus its long tangent is a rotation of the negative gate tangent
through angle $\pm\delta+O(H/W)$. The other long tangent differs
from the gate tangent by $O(H/W)$. Replacing the positions by the
gate endpoints costs at most $H$. Since $z(0)=z(L)$, the sum in
\eqref{eq:simple-opposite} is, up to sign,
\[
 q(e)\sin\delta+O\bigl(|z(0)|\delta^2+R H/W+H\bigr),
\]
where $e=0$ or $L$ is the endpoint of the reversing arm.
Use $|q(e)|\gtrsim R$, $|z(0)|=O_K((\epsilon+a)R)$ and
$\delta>C_0 H/W$.

We seek a real interval of length $\gtrsim\delta R$ in $[A,B]$
without through hits, with $|Z|\gtrsim\delta R$ throughout.
Whenever a through-free open interval has endpoint values differing
by $d\gtrsim\delta R$, such an interval exists. From the endpoint
of larger modulus move inwards by distances between $d/(8C)$ and
$d/(4C)$, where $C$ is a Lipschitz constant for $Z$. This keeps the
closed interval strictly inside. If there are no through hits, use
\eqref{eq:simple-opposite} and $B-A\asymp R$ directly.

Otherwise let $U,V$ be the first and last through hits. The gate
cannot itself be through, for then both arms would have length zero.
The two ends lie in one region cut out by the crossed through chords.
If either $|Z(A)-Z(U)|$ or $|Z(B)-Z(V)|$ is at least a quarter of
$|Z(A)+Z(B)|$, the corresponding outer interval suffices. Otherwise
\[
 |Z(U)+Z(V)|\gtrsim\delta R .
\]
The two crossings cannot be on the same line, since leaving and
re-entering the initial region across that line gives opposite values.
Thus this region has two different bounding chords and is interior
in their linear order. Again take a farthest crossed through line
from $o$. Its distance $s_*$ is $\gtrsim\delta R$. By the perpendicular
foot argument its far side is an extreme region. In particular it
does not contain the gate. A far-side excursion is therefore unbroken,
has no intervening through hit, and has endpoint values $s_*,-s_*$
in some order. This proves the required interval assertion.

Take $2^{-j-1}<\delta\le2^{-j}$. With $h_0$ chosen sufficiently large
at the outset, all hits in this interval have a vertex counted
by $P_j$. Indeed the deep square has diameter much smaller than the
lower bound on $|Z|$ there, and no through edge occurs. A sparsest
window of length a small multiple of $\delta^2W$ has
$O(1+P_j\delta x)$ internal hits. Use it for the residual interval
in Lemma~\ref{lem:angle}, with the reversing arm for the angular part.
The extra cost is $O(1+P_j^2 4^{-j}x^2)$.

\paragraph{Summation.}
All choices of windows, angles and compulsory values precede the
requests. The costs $O(n(1+S))$ and $O(n(T+S))$ sum to $O(n^2)$,
as do the grid costs. By \eqref{eq:simple-area}, the nonconstant
terms in \eqref{eq:simple-level} and in the residual cost sum to
\[
 O\left(\sum_{j\ge0}(1+j)^2 2^{-j}\sum_Q M_Q P_j\right)=O(n^2).
\]
The compulsory lists have total size $O(n)$. For windows, including
residual windows, write $b$ for the subdivision factor and $m$ for
the number of internal hits. We have proved $\sum b=O(n)$ and
$\sum m^2b=O(n^2)$, with $b=1$ for residual windows. Hence
$\sum mb=O(n^{3/2})$ by Cauchy--Schwarz. This bounds the extra marks
per coarse edge by Lemma~\ref{lem:window} and the visit bound.
The angular parts use $O(\sqrt n)$ steps each, so their per-section
bounds give the same conclusion. All constructions preserve strictness
and add no further end marks.\qed

\section{Returns of integral width}\label{sec:pure}

In a pure return the two end intervals overlap.  Write \(W=Nw\) for the
width, with \(N\ge2\) integral, and take \(p_k(t)=p_0(t+w)\).
The physical seam has coordinate interval \([0,W+w]\).  Only its
two lips \([0,w]\) and \([W,W+w]\) are free to receive outside marks.
A point of the overlap must come back one pitch lower in the end
coordinates.  We first try to distribute this displacement among the
sectors, using diameter disks throughout.  The difficult case is a
nearly circular path with very little squared progress.  There the
geometry forces most of the pitch to be carried by certain short
groups of sectors.  Section~\ref{sec:pulses} treats those groups.

\begin{proposition}\label{prop:pure}
For the selected pure returns there are numbers \(B\ge1\), one per
return, with \(\sum B=O(n)\).  Each return may yield \(O(B)\)
simple strips to be treated by Proposition~\ref{prop:simple}.
The remaining part requires \(O(B)\) compulsory end marks.
Given \(S\) further lip requests, including any from the simple
strips, it uses \(O(n(B+S))\) marks, at most
\(O(\sqrt n(B+S))\) per section.  The witnesses are strict, with
diameter disks at the ends.  No further end marks are required.
\end{proposition}

All cuts and compulsory values below depend only on the geometry.
If a construction requires the phase set \(G\) at both ends, install
\(G\cup(G+w)\) on the physical seam.  After receiving the lip
requests read the two restrictions in their respective coordinates.
Their combined size is at most \(4|G|+S+O(1)\).  A shifted mark in
the opposite list is simply a request there.

Two cuts will be useful.  At cost \(B=N\) we can split the return
into \(N\) simple strips of width \(w\).  Consecutive pieces share
their end lists.  We may also split off just some of these strips
at either end of the phase interval, leaving a shorter pure return.
The compulsory values of each new neighbour enter the shared list
before filling.  In particular, we can suppose \(N\ge7\).

Alternatively, to put the seam at section \(j\), traverse the suffix
at phase \(t\) and the prefix at \(t+w\), for \(0\le t\le W-w\).
The old join is a single internal crossing.  The omitted prefix
on \([0,w]\) and suffix on \([W-w,W]\) carry the two lip lists
bijectively between the old and new seams.  They transmit compulsory
values outwards first, then carry the final lists at cost
\(O(k(B+S))\).  Each retained step and each discarded step belongs
to its original sweep.  In applying a window or angle test on a
cyclic interval, we can cut at its start.  No angle changes, and
each boundary length retains at least a fraction \(1-1/N\) of its
old value, since every radius is positive affine and
\[
 r(w)\ge(1-1/N)r(0),\qquad r(W-w)\ge(1-1/N)r(W).
\]

\subsection{Two grids of diameter disks}

Put
\[
 a_j=1-\cos\theta_j,\quad A=\sum_j a_j,\quad
 E(t)=\sum_j a_j r_j(t)^2,\quad e=\min_{[0,W]} E,\quad
 \widehat e=e+Aw^2 .
\]
Here \(E(t)\) is comparable to the sum of the squared step lengths
at phase \(t\).  Consider a grid of physical marks \(z\in[w,W]\),
including both extremes.  Move a mark from \(z\) to \(z-w\) in
phase, staying between those values.  Send each additional initial
lip phase \(x\in[0,w]\) to \(0\), and reach each additional terminal
phase \(y\in[W-w,W]\) from \(W\).  Include the two stationary
boundaries.  The two end lists now agree physically on the overlap.

Suppose a mark at radius \(r\) lies strictly between the radii
\(a,b\) of a gap on the opposite leg of step \(j\).  Its partner on
that leg is outside the open gap.  If the displacement on this step
has magnitude \(d\), the negative term in the diameter test is at
most \(d(b-a)\), while the positive term is \(a_jr(a+b)\).
This argument works in either direction, even when trajectories
cross or coincide.  Thus a grid of spacing at most \(g/2\) with
\(w<g/4\) suffices whenever we can arrange
\begin{equation}\label{eq:pure-move}
 d g\le \tfrac12 a_j r^2
\end{equation}
at either radius of each moving mark.  Indeed every gap has length
at most \(g\) by the presence of the grid trajectories, and
\(a+b>r\).  Dividing \([w,W]\) into \(\lceil2(W-w)/g\rceil\)
equal intervals gives this uniform grid with \(B=1+W/g\).

\begin{lemma}\label{lem:variable-grid}
A pure return admits the bound of Proposition~\ref{prop:pure}
individually with
\[
 B=1+\min\left\{A^{-1/2},\ \frac{w}{\sqrt{A\widehat e}},\
                     \frac{Ww}{\widehat e}\right\}.
\]
\end{lemma}

\begin{proof}
Measure lengths in pitch units, so \(w=1\) and \(W=N\).
First let \(A\le1\) and \(e\ge10^6\).  For an integer grid mark
\(z\) write
\[
 H(t)=\sum_j a_jr_j(t),\qquad m_j=\min_{[z-1,z]}r_j .
\]
Since the radii have slopes \(\pm1\), \(0\le r_j(z)-m_j\le1\).
If \(H(z)>16\), divide the unit displacement in proportion to
\(a_jm_j\).  The denominator exceeds \(15\), hence \(d<a_j r\)
and the diameter test holds for every gap, regardless of its length.
Otherwise divide in proportion to \(a_jm_j^2\).  The denominator
is at least \((\sqrt{E(z)}-\sqrt A)^2>.99E(z)\) by the triangle
inequality.  It suffices now that any gap into which this mark
intrudes have length at most \(E(z)/2\).  Use the shares for \(1,N\)
also on the respective lips, scaled to the displacement required.

Install \(1,N\) in all cases.  If \(\{H\le30\}\cap[1,N]\) is
nonempty, enlarge this interval by four on either side, round
outwards to integers and clip to \([1,N]\), obtaining \([u,v]\).
Starting with \(u\), install successive values
\[
 y\longmapsto \min\{v,\ y+\lfloor10^{-4}E(y)\rfloor\}
\]
until \(v\) is installed.  Here \(|H'|\le1\), so \(H\le35\) and
\(|E'|\le70\) throughout \([u,v]\).  Any installed \(z\) with
\(H(z)\le16\) has grid neighbours on both sides within this interval,
except at the actual ends where the stationary boundary suffices.
Indeed an interior endpoint of \([u,v]\) has \(H\ge30\).
The preceding spacing is at most \(10^{-4}E(z)/.993\), the next
at most \(10^{-4}E(z)\).  These two spacings plus two units of
motion bound every relevant gap on either leg by
\(2.1\cdot10^{-4} E(z)\), also for a lip trajectory.  The
neighbouring trajectories stay in the respective unit intervals,
so they bound the gap even if two trajectories touch.
The grid size is
\[
 O\left(1+\int_0^N\frac{dt}{E(t)}\right)
 =O\left(1+\min\{N/e,1/\sqrt{Ae}\}\right).
\]
Indeed \(E\ge10^6\), so rounding down keeps at least
\(.99\cdot10^{-4}E(y)\) in a full increment. Since \(|E'|\le70\)
there, each contributes a fixed positive amount to the integral, and \(E(t)\ge e+A(t-t_*)^2\) at a minimizer \(t_*\).
This gives the stated bound since \(\widehat e\asymp e\) here.

For \(A\le1\) and \(e<10^6\) the stated \(B\) dominates a constant
times \(1+\min\{A^{-1/2},N\}\).  Split off
\(\lceil2000/\sqrt A\rceil\) unit strips at each end, or split
everything if fewer than two would remain.  Every remaining radius
is at least \(2000/\sqrt A\), so the preceding case applies with
cost \(O(1+A^{-1/2})\).  For \(A>1\) split off twenty at either end
with the same convention.  On the remainder \(\sum a_jm_j\ge20A\),
and the linear shares work with the two extreme marks alone.
Each grid costs \(O(B+S)\) per section.
\end{proof}

\subsection{Localization}

Choose a path minimizing \(E\), with start \(y\) and diameter \(R\).
In particular \(w\le R\).  Fix a large absolute \(K_0\).  As in
Lemma~\ref{lem:mass}, assign a square \(Q\) of side comparable to
\(R\) containing \(B(y,4K_0R)\) in one of the nested grids.  For
\(U=\min(1,W/R)\) we have
\begin{equation}\label{eq:pure-area}
 \sum_{\text{returns assigned to }Q} U=O(1).
\end{equation}
Indeed a one-sided phase interval of length
\(\min(W,R)/4\) at the minimizer has all paths inside \(Q\) and
of diameter at least \(R/2\), by unit transverse speed.  Integrating
length over phase gives the area swept, and the open sweeps are
disjoint.

Use vertex masses \(m(v)=1+\deg v\) and write \(M_Q\) for their
sum in \(Q\).  When \(M_Q>0\) take the heavy descendant \(D\)
at fixed depth with diameter at most \(\epsilon R\), and the vertex
\(o\) on its heavy chain.  Put
\[
 P_0=\sum_{v\in Q\setminus D} m(v),\qquad
 F=1+P_0+\sum_{v\in Q}m(v)|v-o|/R .
\]
By Lemma~\ref{lem:discount} and \eqref{eq:pure-area}, on returns
with \(M_Q\ge\sqrt n\) the quantities
\begin{equation}\label{eq:pure-budget}
 1+U\min(\sqrt n,F)
\end{equation}
sum to \(O(n)\).  The additive one in \(F\) is charged once per
return.  There is also a total allowance \(O(n)\) for charging
\(W/|e_j|\) a bounded number of times per internal occurrence of
a physical edge \(e_j\).  Indeed the intervals of width \(W\) have
disjoint interiors on each bank.  The same bound holds after a cut,
including the old seam, by using the retained width.

The grid lemma always permits \(B=O(1+U\sqrt n)\).  In fact the
angular range of a full directed return is at least \(\pi\).
Otherwise a projection increases strictly along the path, hence
separates its two endpoints and is injective on the gate line.
Every intervening hit of that line lies on the physical gate, where
all crossings in this open semicircle have the same sign.  Two
successive such crossings are impossible.  Thus
\(A\gtrsim1/k\) and also \(e\gtrsim R^2/k\) by Cauchy's inequality.
For \(W\ge R\) use the angular term.  For \(W<R\) split into unit
strips if \(w\ge R/\sqrt n\), and use \(Ww/\widehat e\) otherwise.
This takes care of \(M_Q,F\ge\sqrt n\).

For \(M_Q<\sqrt n\) use the ball \(B(y,K_0R)\) with no core.
Otherwise we now have \(F<\sqrt n\).  If \(D\) meets this ball,
take \(D\) as core and enlarge the ball to \(B(y,4K_0R)\).
If it misses, keep the smaller ball and use no core.
Call a crossed edge \emph{through} if both endpoints are outside
the chosen ball.  Call it \emph{long} if it is through or joins
the core to an endpoint outside the ball.  Each remaining hit is
either on an edge within the core or is \emph{light}, with an
endpoint in the ball outside the core.  The bounded visit count
gives \(O(M_Q)\) light hits in the first case and \(O(P_0)\) in
the second, including when \(D\) misses the smaller ball.

With no core and no through edge, apply Lemma~\ref{lem:angle}
to the whole word.  With no core but a through edge, take a through
line at maximum distance from \(y\).  With a core, make the same
choice relative to \(o\) if the maximum exceeds \(\epsilon R\).
In each case the far side of this line contains no other through
chord in the ball.  Indeed the perpendicular feet of all through
lines lie inside the ball since the lines meet \(B(y,R)\).
Every other foot lies strictly on the near side, and the complete
chords cannot intersect.  If the maximum is zero there is only
one line and either side works.

Read the hits cyclically.  There is an excursion entering the far
side of the chosen line and leaving it at the next hit, with
opposite crossing signs.  To see this, take an interior phase
arbitrarily near the reference phase and close along its gate.
All line hits in the ball are physical.  The closing interval
misses the line unless on it, in which case the two end hits count
as one transverse crossing since their tangents agree.  The far
side contains no core point, and a physical edge from the core
cannot reach it across the through chord.  Thus only light hits
intervene.  Apply Lemma~\ref{lem:angle} after cutting if needed.
Here and below an angular test with \(O(1+\sqrt n)\) steps costs
\(O(n(1+S))\), with \(O((1+\sqrt n)(1+S))\) marks per section.
We are left with a core, \(F<\sqrt n\), and all long supports
within \(\epsilon R\) of \(o\).

\subsection{The pitch measured at long sections}

We record the common estimate needed for two different width
ranges.  The long sections serve as \emph{anchors} in cyclic
order.  A block joins consecutive anchors.  Write \(p_i\) without
an argument for the number of steps in block \(i\), and
\(\alpha_i\) for its total absolute turn.  A one-step block is
ordinary, and each other block is a \emph{pulse}.  For this
calculation index the anchor positions and frames by
\(x_i,u_i,n_i\), where \(n_i=Ju_i\) is the forward tangent.
With the two ends taken along the same block put
\begin{equation}\label{eq:pure-defect}
 J_i=\frac{(x_{i+1}-x_i)\cdot(u_i+u_{i+1})}
                 {1+u_i\cdot u_{i+1}} .
\end{equation}
This quantity is phase independent by orthogonality of
\(u_{i+1}-u_i\) to the sum.  It vanishes on ordinary blocks.

\begin{lemma}\label{lem:pure-pitch}
Suppose there are long sections, all intermediate hits are light
and each pulse has absolute turn at most \(1/4\).  On three interior
phases \(t_0-w,t_0,t_0+w\) suppose the paths have lengths
comparable to \(R\), lie at distances between \(cR\) and \(CR\)
from \(o\), and have \(u\) uniformly close in angle to one
consistent radial sign, with error sufficiently small in terms of
\(c,C\).  Suppose the long sections have reaches at least \(c'R\)
in both directions.  Require the three paths to be inside the enlarged
local ball for the through edges. In the two applications below, their
distances from the reference path are at most \(3w\) and \(W_0\),
respectively, including the portion across the seam. Let \(l_i\) be the sum of the three lengths
of block \(i\), counting its steps in the original word even if
the block straddles the seam.  Then
\begin{equation}\label{eq:pure-weights}
 \left|w-\sum_i J_i\right|\lesssim
       \frac{F}{R}\sum_i l_i^2/p_i .
\end{equation}
If also \(\sum_i\alpha_i=O(1)\), the same left side is at most
\(C_1 FR\sum_i\alpha_i^2/p_i\).
\end{lemma}

\begin{proof}
Scale \(R\) to one.  Choose \(u\) outwards, changing the orientation
of \(J\) if necessary.  This changes the signs of both pitch and
defects together.  Write \(\omega\) for the signed pitch and set
\[
 q_i=(x_i-o)\cdot u_i,\qquad z_i=(x_i-o)\cdot n_i .
\]
Thus \(q_i\gtrsim1\) and \(|z_i|\le\epsilon\).  On a local
(non-through) anchor with core endpoint \(v_i\) put \(d_i=|v_i-o|\),
so \(|z_i|\le d_i\).  On through anchors put \(d_i=0\).
The visit bound gives
\[
 D_*:=1+\sum_i d_i+\sum_{\text{pulses}}p_i\lesssim F,
 \qquad \sum_{\text{pulses}}p_i\le
                  2\sum_{\text{pulses}}(p_i-1)=O(P_0).
\]

Use \(b_i=l_i\) for the first assertion and \(b_i=\alpha_i\)
for the second.  In either case
\(\sum b_i\asymp1\).  Write \(E_b=\sum b_i^2/p_i\).
Any cyclic interval of at most one turn around the word can be
followed starting at \(t_0\), using \(t_0+w\) after the seam,
or \(t_0-w\) when going backwards.  There is no connecting
segment to pay for.  The values \(z_i\) are unchanged, and
\(l_i\) bounds the length used in block \(i\).
On an interval with \(h=\sum b_i\) sufficiently small, the
tangents lie in a cone of aperture less than \(\pi/3\).  For
length this follows from radiality and the \(O(h)\) variation
of the position argument.  For turn it is immediate.
The oriented endpoint angle is \(O(h)\) in both cases.
Indeed for length the reaches imply the two lines would
intersect within both edges if the sine exceeded a sufficiently
large multiple of \(h\).  In particular, writing \(\delta_i\)
for the principal angle from \(u_i\) to \(u_{i+1}\),
\begin{equation}\label{eq:pure-tangent}
 |\tan(\delta_i/2)|\lesssim b_i .
\end{equation}
For larger \(b_i\) this follows from acuteness or the pulse
turn bound.

First find a terminal bound \(T\) for the comparison.  If through
anchors occur, take \(T\) equal to the largest distance of their
supports from \(o\).  For \(T>0\) consider the far excursion at
a maximizing line as above.  This time it may contain local
anchors.  One can start at a crossing of the line and follow the
word to the corresponding crossing one lap later.  The crossing
signs there agree, so there must be a reversed crossing in between.
The order and signs of the hits are independent of phase.  No
other through chord is on the far side by the perpendicular-foot
argument.  All intervening anchors have \(d_i\ge T\), since their
physical edges reach the core without crossing the line.  The
excursion therefore uses \(O(D_*/T)\) steps.  Its ends have
opposite tangents and are separated by distance \(\gtrsim1\)
on their common line, since the transverse directions are
opposite and \(q_i\gtrsim1\).  In either choice of \(b\), Cauchy's
inequality gives
\[
 1\lesssim\left(\sum_{\rm excursion} b_i\right)^2
       \le E_b\sum_{\rm excursion}p_i\lesssim E_bD_*/T .
\]
Without through anchors use \(T=\min d_i\).  Then
\(T\sum p_i\lesssim D_*\) and \(\sum b_i\asymp1\).
Thus \(T\lesssim E_bD_*\) in all cases.

Next, from a local anchor \(i\) to an anchor \(j\) at sufficiently
small forward distance \(h=\sum_{i\le r<j} b_r\) we claim
\begin{equation}\label{eq:directed-pure}
 z_i-z_j\lesssim h\max(d_i,d_j).
\end{equation}
Let \(\delta\) be their directed angle in the short cone.
The displacement projects positively on both endpoint tangents.
If \(\delta\le0\), then
\(z_i(\cos\delta-1)-q_i\sin\delta\ge0\), since
\(|z_i|\ll q_i\), so \(z_j\ge z_i\).
For \(\delta>0\) the two backward rays along the coarse edges meet
at \(X\).  The distances to the intersection are the positive
displacement projections on the opposite tangents divided by
\(\sin\delta\).  At least one such edge, say \(a\), ends at or before
\(X\).  If local, it ends at its core vertex in this direction,
so
\((X-o)\cdot u_a\le d_a\) and
\(|(X-o)\cdot n_a|\le d_a\).
Consequently \((X-o)\cdot(u_i+u_j)\le3d_a\).
For a through edge the axial coordinate at \(X\) is negative
with magnitude at least the inward reach beyond the foot,
far larger than \(\epsilon\), giving a nonpositive bound.
Now use
\[
 z_i-z_j=(X-o)\cdot(u_i+u_j)\tan(\delta/2)
\]
and \(|\delta|\lesssim h\).  Reversal of travel gives the same
claim in reverse order with \(-z\), keeping \(u\) fixed.

From any local \(i\) follow the list up to the first through
anchor, or up to the first minimum weight if there are no through
anchors.  Jump each time to the first subsequent weight no larger
than the current one.  A short jump costs at most a constant times
its \(b\)-length times the departing weight by
\eqref{eq:directed-pure}.  On a long jump from \(a\), stop and
use \(z_a\le d_a\), at the same cost.  On every covered block
the departing weight is no larger than \(d_i\) or the weight
at the start of that block.  The terminal value has modulus at
most \(T\).  Going backwards uses the other endpoint weights.
Thus, with \(g_i=b_{i-1}+b_i\), also at through anchors,
\[
 |z_i|\le T+C_2\sum_r g_r\min(d_i,d_r).
\]
Since \(\min(d_i,d_r)\le\sqrt{d_i d_r}\), we obtain
\[
 \sum_i g_i|z_i|
 \lesssim T+\left(\sum_i g_i\sqrt{d_i}\right)^2
 \lesssim T+E_b\sum_i p_i(d_i+d_{i+1})
 \lesssim E_b D_* .
\]
The last sum counts ordinary endpoints at most twice and charges
each pulse its full step count.

Finally follow one lap starting at an anchor at phase \(t_0\).
Expanding the vector in \eqref{eq:pure-defect} in the two frames
gives
\[
 q_{i+1}-q_i=J_i+\tan(\delta_i/2)(z_i+z_{i+1}).
\]
The left sides add to \(\omega\).  Apply \eqref{eq:pure-tangent}
and the last sum estimate, then restore the scale and sign.
\end{proof}

\subsection{Widths comparable to or larger than the diameter}

Fix a small constant \(\xi>0\), chosen below.  Suppose
\(W\ge\xi R\), so \eqref{eq:pure-budget} allows \(O(F)\).
If the steps incident to light hits carry total absolute turn
at least a small constant \(a>0\), then \(A\gtrsim1/(1+P_0)\)
by Cauchy's inequality.  Use Lemma~\ref{lem:variable-grid}.
Assume henceforth this turn is less than \(a\).

Temporarily count edges entirely in the core as anchors too.
There is an anchor since the whole turn is at least \(\pi\).
At each anchor \(|z|=|(x-o)\cdot n|\le\epsilon R\).
Between successive anchors separated by light hits the reference
length is \(O((\epsilon+a)R)\).  Indeed project onto the initial
forward tangent.  Each unit of travel contributes at least
\(\cos a\), the endpoint projections differ by at most
\(2\epsilon R+O(aR)\), and a closing segment along the seam
contributes at most \(wa\).  The constants here may depend on
\(K_0\).  Hence \(|z|=O((\epsilon+a)R)\) throughout such a block,
also across a seam since \(z\) is unchanged there.  In a single
sector between anchors, \(z\) is the projection of the
pivot minus \(o\) onto the tangent.  Its sine interpolation
from the endpoint values has nonnegative coefficients summing
to at most \(\sqrt2\).  This proves the same bound everywhere.

Some point is at distance at least \(R/2\) from \(o\).
On any connected portion at distance at least \(R/8\), \(u\)
has one radial sign and angular error \(O(\epsilon+a)\).
Between the first and last long hits the length is \(O(R)\)
by Lemma~\ref{lem:winding}.  No core edge occurs there.  Parts
without intervening long hits lie within a light block or a
single sector, whose length is controlled by its chord by
acuteness.  Thus the entire portion has length \(O(R)\).
Its radial speed is \(O(\epsilon+a)\), precluding a drop from
\(R/2\) to \(R/8\) for small enough \(\epsilon,a\).  The whole
path is therefore annular, of length comparable to \(R\), and
no core edge occurs.  The axial coordinates of its ends have
the same sign and magnitude \(\gtrsim R\), and their \(z\)'s
agree.  Comparing squared distances to \(o\) gives
\(w=O((\epsilon+a)R)\).

Ordinary sectors have radii \(\gtrsim R\), since the pivot is
an endpoint of a long edge.  Their total turn is \(O(1)\) by
the length bound, and the pulses together turn by less than
\(a\).  Choose \(t_0\) by projecting the minimizing phase onto
\([2w,W-2w]\).  The three phases of Lemma~\ref{lem:pure-pitch}
are within \(3w\) of the minimizer.  They retain the annulus,
radial sign and long reaches, and their lengths change by
\(O(w)\) by the total turn bound.  Hence that lemma applies.
Blockwise Cauchy and the step length variation at most
\(3w\theta_j\) give
\[
 \sum_i l_i^2/p_i\lesssim e+Aw^2,\qquad
 \sum_i\alpha_i^2/p_i\lesssim A.
\]
For a pulse \(|J_i|\lesssim l_i\alpha_i\), by projecting each
tangent on the bisector of the two transverse directions.
As \(p_i=O(F)\) on pulses, their absolute defects sum to
\(O(F\sqrt{\widehat e A})\).  Taking the geometric mean of
the two bounds on the discrepancy yields
\(w\lesssim F\sqrt{\widehat e A}\).  The second term of
Lemma~\ref{lem:variable-grid} now suffices.

\subsection{Narrow returns}

Write \(W_0<\xi R\) for the original width.  The following argument
finds a seam from which every complete block has small turn, or
already gives the required construction.  A portion with only
light internal hits has \(O(1+P_0)\) steps.  If its angular range
is at least \(\pi\), apply Lemma~\ref{lem:angle}.  If its progress
on each boundary is at least a fixed small multiple of the width,
apply Lemma~\ref{lem:window} with \(B=O(1)\).  The windows may be
chosen separately.  Either alternative costs \(O(n(1+S))\) and
\(O(\sqrt n(1+S))\) per section.  In particular, a continuous
portion of length at least \(\lambda R\) at one phase suffices,
for fixed small \(\lambda>0\).  Enlarge it to full steps.  Unless
the angular test applies, the length changes by at most
\(\pi W_0\), since its phase derivative is the signed tangent
turn up to sign.

Take a point of the reference path at distance at least \(R/2\)
from \(o\).  Towards the farther end in arclength we have at least
\(R/2\) of travel.  During the first \(R/4\) there is a long hit,
or all intervening hits are light and the preceding test applies.
Put the seam at this long hit.  If a cut was needed the retained
width is \(W=W_0-w\), otherwise \(W=W_0\).  The new ends lie at
distance at least \(R/5\) from \(o\).  At corresponding angular
positions the middle path differs from the old reference path
by at most \(W_0\), including across the old join.  In particular
its diameter is at least \(R-2W_0\).

\begin{lemma}\label{lem:pure-narrow}
Unless one of the preceding tests succeeds, the middle path
stays at distance at least \(R/16\) from \(o\) and has length
comparable to \(R\).  It satisfies Lemma~\ref{lem:pure-pitch}
with \(t_0=W/2\).  All long reaches and ordinary step radii are
at least \(R/40\) throughout the strip.  A block of middle length
\(L_i\) has length between \(.99L_i\) and \(1.01L_i\) at every
phase, and absolute turn at most \(4a\).
\end{lemma}

\begin{proof}
Follow the middle path up to its first possible drop to \(R/16\).
Each long hit so far has inward and outward reaches at least
\(R/40\), even allowing phase changes.  A core endpoint is at
distance at least \(R/16-\epsilon R\) from the hit, and an
outside endpoint at distance at least \((K_0-1)R-2W_0\).
All intervening nonlong hits are light.

Consider two consecutive long hits in this prefix, at arclength
separation \(L\).  If \(L\ge\lambda R\) use the preceding test.
For smaller \(L\), hits on the same edge must be opposite since
the supporting line is physical nearby.  This gives the angular
test.  For distinct edges the two oriented directions differ by
\(O(L/R)\) by Lemma~\ref{lem:crosscut}.  Indeed the arc stays
inside a disk where both lines are disjoint complete crosscuts,
and it leaves the first and approaches the second in the region
between them.  The lift cannot wrap since the angular test has
failed.  The length derivative is therefore \(O(L/R)\), giving
the stated one percent variation for small enough \(\xi\).
If \(L\ge2aW\) use the two windows.  Otherwise the middle radii
are at least \(W/2\), so the absolute turn is at most
\(2L/W<4a\).

At long hits the transverse direction has angular error
\(O(\epsilon)\) from a radial direction up to sign.  The
position argument varies by at most \(16L/R\) within a block.
The small absolute turn therefore preserves one sign throughout
all complete blocks, with error \(O(\epsilon+a)\).
Lemma~\ref{lem:winding} bounds their combined length by \(O(R)\),
so the radial change is \(O((\epsilon+a)R)\).  The incomplete
last block contributes less than \(\lambda R\), or we could
enlarge it to full steps and use the length test.  This cannot
account for the proposed drop.  Here we choose \(\epsilon,a\)
and \(\lambda\) after \(K_0\), with \(\lambda\ll1/40\) and
the total possible drop less than \((1/5-1/16)R\).  Then choose
\(\xi\) small enough for the reach and length comparisons,
including \(\pi\xi<\lambda/2\).

This proves the assertions for the whole middle path, using its
diameter for the lower length bound.  The radial estimates hold
with slack on the neighbouring phases since displacements are at
most \(W_0\) and directions are fixed.  The seam is an anchor,
and all three phases are interior.  The ordinary pivot is an
endpoint of a long edge, giving the radius assertion.
\end{proof}

\subsection{Choosing the displacement scale}

Set
\[
 E'=\sum_i L_i^2/p_i,\qquad
 \mathcal D=C_*\left(\frac1W+\frac FR+
       \sum_{j\ \text{internal to pulses}}\frac1{|e_j|}\right),
 \qquad g=\frac{\eta}{\mathcal D}.
\]
Block lengths are affine in phase.  Their values on the three
phases add to \(3L_i\) exactly, so \eqref{eq:pure-weights} gives
\begin{equation}\label{eq:pure-narrow-discrepancy}
 \left|w-\sum_{\text{pulses}} J_i\right|
       \le C E'\mathcal D .
\end{equation}
No bound on the sum of the absolute turns is used here.
Take \(C_*\) large enough that \(\mathcal D\) dominates the sum
of the quantities \(D_i\) of Section~\ref{sec:pulses}.  Each
pulse needs two end terms \(1/R\), and each internal term capped
at length \(R\) costs at most \(1/R+1/|e_j|\).  The pulse step
count is \(O(P_0)\).  Thus \(B=1+W/g\) is affordable by
\eqref{eq:pure-budget} and the physical edge charges for any
fixed \(\eta>0\).

Choose \(c_0>0\) as in Proposition~\ref{prop:pulse} for the
constant in \eqref{eq:pure-narrow-discrepancy}.  Take \(\eta\)
sufficiently small for that proposition and for the diameter
estimate below.  Fix a small cutoff \(\tau\) for \(L_i/g\) on pulses.
For windows of length \(\tau g/2\) fix \(0<\sigma<\tau/2000\).
Divide each half of the width into \(\lceil W/(2\sigma g)\rceil\)
equal parts. The guard spacings then lie in \([\sigma g/2,\sigma g]\).
Take the cutoff \(\rho\) for \(w/g\) small enough for
Proposition~\ref{prop:pulse} and less than \(\sigma/2\).

If \(w\ge\rho g\), split into \(W/w=O(B)\) simple strips.
Otherwise, if a pulse has \(L_i\ge\tau g\), both boundary lengths
exceed \(\tau g/2\) by Lemma~\ref{lem:pure-narrow}. The guard spacing
is less than a thousandth of this window length. Install the grid
and its translate by \(w<\sigma g/2\) on the seam, reading the
extra marks as requests in the other list. Lemma~\ref{lem:window}
costs \(O(k(B+S)+p_i^2B)\) in total and
\(O(B+S+p_iB)\) per section, as required since
\(p_i=O(\sqrt n)\).

If \(E'\mathcal D\ge c_0 w\), then \(gw\le(\eta/c_0) E'\).
Use the uniform grid, allocating each requested displacement
among the blocks in proportion to \(L_i^2/p_i\).  Ordinary radii
are comparable across the width, so \eqref{eq:pure-move} holds
there.  In a pulse keep the steps whose radii at the entering
phase of the mark are at least \(W/10\).  The discarded steps
have total progress at that phase at most \(L_i/5\), by comparison
with their middle radii.  The retained progress is at least
\(.79 L_i\).  Thus on the retained steps the sum of \(a_j r_j^2\)
at entry is \(\gtrsim L_i^2/p_i\).  Divide the block displacement
in proportion to these terms.  All radii used for a move change
by at most \(w\ll W/10\), giving \eqref{eq:pure-move} for small
enough \(\eta/c_0\).

In the remaining case \(w/g<\rho\) and \(g/W\le\eta\), so
\(W/w>1/(\rho\eta)>12\). Each pulse has \(p_i-1\) internal light
hits, hence \(\sum_{p_i>1}p_i=O(P_0)\). Together with
\(gD_i\le\eta\), these estimates ensure that all hypotheses of Proposition~\ref{prop:pulse}
hold, with the positive pitch convention of
\eqref{eq:pure-defect}.  Its end lists and bounds complete
the proof of Proposition~\ref{prop:pure}.

\section{Transport through short pulses}\label{sec:pulses}

A mark that goes once around the strip returns at a parameter higher by
\(w\). We must move the list down by exactly \(w\) during the circuit.
The diameter test allows a displacement proportional to the sum of
squared step lengths. In the remaining case of Section~\ref{sec:pure}
this allowance can be too small. We use the transverse displacement
of a whole block instead. Three auxiliary powers move a gap through the block (Figure~\ref{fig:corner}),
regardless of the number of changes of turn.

Write \(p_j(t)\), \(0\le t\le W\), for the point on the \(j\)-th
section of the strip, with transverse unit vector \(u_j\) and forward
tangent \(n_j=Ju_j\), where \(J\) is a quarter-turn. We use the same
notation on intermediate angular sections. Real sections are the ones
on the edges of the triangulation. A list contains both endpoints of
its interval. We count a point common to two lists only once on the
physical edge.

\begin{proposition}\label{prop:pulse}
Consider an embedded strip of acute sectors with positive radii,
\(W=Nw\), \(N\) an integer, \(W>12w>0\), and
\(p_k(t)=p_0(t+w)\) on the common part of the seam.
Partition its \(k=O(n)\) steps into blocks. Write \(p_i\) without
an argument for the number of steps in block \(i\), and measure its length
\(L_i\) at \(t=W/2\). Call a block with \(p_i>1\) a pulse and assume
\(\sum_{p_i>1}p_i=O(\sqrt n)\). At every block boundary suppose that
both reaches are at least \(cR\) throughout the section, and that
the radii of single-step blocks are at least \(cR\), with \(c>0\)
fixed and \(W/R\) sufficiently small.

For a pulse from \(A\) to \(B\) put
\[
 J_i=(p_B(t)-p_A(t))\cdot\frac{u_A+u_B}{1+u_A\cdot u_B},
 \qquad D_i=\sum_{j=A}^B\frac{1}{\lambda_j},
\]
where \(\lambda_A=\lambda_B=R\) and
\(\lambda_j=\min(R,|e_j|)\) for the intervening physical edges.
The defect \(J_i\) is independent of \(t\), since
\(u_B-u_A\) is perpendicular to \(u_A+u_B\). Fix \(C>0\) and suppose
\begin{align}
 E'&=\sum_i L_i^2/p_i,\qquad
 \mathcal D\ge\max\bigg\{\frac1W,\sum_{p_i>1}D_i\bigg\},
 \qquad g=\eta/\mathcal D, \notag\\
 \bigg|w-\sum_{p_i>1}J_i\bigg|&\le C E'\mathcal D,
 \qquad E'\mathcal D\le c_0w. \label{eq:pulse-budget}
\end{align}
Take \(c_0,\eta\), the upper bound for \(L_i/g\) on pulses, and the
upper bound for \(w/g\) sufficiently small, in that order.

One can prescribe \(O(1+W/g)\) marks on the physical seam
\([0,W+w]\) before receiving any \(S\) further marks on the lips
\([0,w]\) and \([W,W+w]\). The combined list extends through the
strip with \(O(n(1+W/g+S))\) marks in total and
\(O(\sqrt n(1+W/g+S))\) on each section. There are no further
seam marks.
Each gap has a disk through its endpoints, a diameter disk
at block boundaries. In each incident triangle of the strip this
disk strictly excludes all other boundary sites, including those
outside the strip.
\end{proposition}

\subsection{How much a gap can move}

Fix one pulse and abbreviate \(p=p_i\), \(L=L_i\), \(D=D_i\) and
\(J_{AB}=J_i\). We first record two estimates for the directions.
The total absolute turn is at most \(2L/W\), since every radius
at \(W/2\) is at least \(W/2\). For two ordered real sections \(a,b\)
let \(\theta\) be the signed turn between them and
\(v=p_b(W/2)-p_a(W/2)\). When \(\theta\ne0\) their supporting lines
meet at transverse offsets
\[
 -\frac{v\cdot n_b}{\sin\theta}\quad\text{and}\quad
 -\frac{v\cdot n_a}{\sin\theta},
\]
respectively, by taking scalar products with the two tangents.
Both numerators before negation are positive, since \(v\) is an
integral of tangents in a cone of angle at most \(2L/W\).
For \(A,B\), noncrossing and the two reaches thus imply
\(|\theta|\le C_1L/R\). For an internal section \(j\) one reach
is at least \(\lambda_j/2\). If it is the negative reach, comparing
\(A,j\) bounds the positive turn and comparing \(j,B\) bounds the
negative deviation from \(B\). For the positive reach interchange
the signs. Thus
\begin{equation}\label{eq:pulse-angle}
 |u_j-u_A|+|u_j-u_B|\le C_2L/\lambda_j.
\end{equation}

Let \(\ell(t)\) be the length of the path at \(t\). Its derivative
is the signed total turn, since a radius has slope \(+1\) or \(-1\)
according to the direction of rotation. The small cone rules out
a whole turn. The estimate for \(A,B\) gives
\(.99L\le\ell(t)\le1.01L\), whereas the length of any subarc
changes by at most \(2L|\Delta t|/W\) under a change of parameter.
On each sector the direction stays between its end directions.
Integrating the tangents against the vector in \(J_{AB}\), which
is perpendicular to the bisector of \(n_A,n_B\), gives
\begin{equation}\label{eq:pulse-J}
 |J_{AB}|\le C_3\min\{L^2/W,L^2/\min_j\lambda_j\}.
\end{equation}
Here the first bound uses the cone and the second uses
\eqref{eq:pulse-angle}.

\begin{lemma}\label{lem:pulse-pair}
Let two lists at \(A,B\) have \(s\) gaps in total, all of length at
most \(g\). Pair their gaps in order. A matched gap of midpoint \(m\)
and half-length \(r\) may stay fixed or end with midpoint \(m+fd\)
and half-length \(r+fb\), where
\begin{equation}\label{eq:pulse-motion}
 \begin{gathered}
 0<f<1,\quad d=-J_{AB}+\tau,\quad
 |\tau|\le c_4 L^2/(pg),\quad |b|\le c_5L^2/g,\\
 r\ge 10(|d|+|b|).
 \end{gathered}
\end{equation}
If \(L\ge Kw\), we may leave unpaired arbitrary initial and final
portions of either list, each of width at most \(6w\).
For sufficiently small \(c_4,c_5\), sufficiently large \(K\), and
then sufficiently small \(gD,g/W,L/g,w/g\), the two lists extend
through the pulse with \(O(p^2s)\) marks in total and \(O(ps)\) on
each real section, with strict disks as in
Proposition~\ref{prop:pulse} and no other marks at \(A,B\).
\end{lemma}

\begin{proof}
We construct a disk for each gap on each real section where the gap
survives. Its open chord is the interval we must leave empty there.
We first work with one moving gap. The construction uses the full
displacement \(d\) even when \(f\) is very small.

\paragraph{The two end circles.}
Write \(P_Z(x)=|x-Z|^2-r_Z^2\). For now \(r_Z^2\) may be any real
number. Take
\[
 X=p_A(m),\quad Y=p_B(m+d),\qquad
 r_X^2=r^2,\quad r_Y^2=r^2+2rb+fb^2+(1-f)d^2.
\]
The centre \(Y\) lies on the section by \eqref{eq:pulse-motion},
even if the corresponding diameter extends beyond it.
By \eqref{eq:pulse-J} and \eqref{eq:pulse-motion},
\[
 g(|d|+|b|)\le (C_3g/W+c_4+c_5)L^2,\qquad
 |r_Y^2-r^2|\le 2g(|b|+|d|).
\]
Both right sides can be made arbitrarily small multiples of \(L^2\).

We shall assign a power \(P_j\) to each real section, starting
with \(P_X\) and ending with \(P_Y\). The actual witness uses
\[
 S_j(x)=|x-p_j(m)|^2-r^2,\qquad Q_j=(1-f)S_j+fP_j .
\]
This convex combination has quadratic part \(|x|^2\). At \(A\)
it is the starting diameter power. At \(B\), completing the square
gives the diameter of exactly the required gap, since
\begin{equation}\label{eq:pulse-blend}
 (1-f)\big((t-m)^2-r^2\big)
 +f\big((t-m-d)^2-r_Y^2\big)
 =(t-m-fd)^2-(r+fb)^2 .
\end{equation}

\paragraph{Where to change circles.}
Measure progress by arclength on the path at \(m\), of length
\(\ell=\ell(m)\). Choose two intermediate sections \(T_1,T_2\)
at fractions \(\alpha\in[.33,.40]\), \(\beta\in[.60,.67]\).
We need each cut \(T\) to lie inside a sector with at least
\(h\) of path length on each side in that sector, for every
\(t\in[0,W]\) with \(|t-m|\le4g\), and with
\begin{equation}\label{eq:pulse-cut}
 h\ge c_7L/p,\qquad |u_T-u_A|+|u_T-u_B|\le\varepsilon h/g .
\end{equation}
Here \(c_7>0\) is fixed and \(\varepsilon\) can be chosen small.

Indeed, intersect either progress range with each sector \(j\).
Multiply the resulting subangle by the minimum radius on the
specified \(t\)-interval to obtain \(a_j\). The sum of the \(a_j\)
is at least \(.07\ell-8gL/W\) by the absolute turn bound.
Discard a fragment if \(a_j\) is below any of
\[
 c_8L/p,\qquad C_9gL/\lambda_{j-1},\qquad
 \delta\,\ell_j(m),
\]
where \(\ell_j(m)\) is the whole sector length at \(m\).
Also discard sectors of minimum radius below \(C_{10}g\).
The loss is at most
\(c_8L+C_9gLD+\delta\ell+2C_{10}gL/W\).
Bisect a remaining subangle and take \(h=a_j/2\).
The preceding real direction differs from the end directions by
at most \(2C_2 h/(C_9g)\) by \eqref{eq:pulse-angle}, and the
entire sector angle is at most \(2h/(\delta C_{10}g)\).
Choose \(c_8,\delta\) small, then \(C_9,C_{10}\) large relative
to \(1/\varepsilon\), then \(gD,g/W\) small. This proves
\eqref{eq:pulse-cut} with \(c_7=c_8/2\), even if the two cuts lie
in the same sector.

\paragraph{The middle circle.}
For this calculation order the cuts so that \(h_1\le h_2\).
If necessary traverse the pulse backwards, exchanging the end
powers and using the reversed tangents and the path at \(m+d\).
Then \(J_{AB},d,\tau\) change sign. The progress fractions become
\(1-\beta,1-\alpha\) up to \(O(|d|/W)\) by the subarc estimate.
The original \(4g\) interval still covers the \(3g\) comparisons
below. We use the names of the quantities in the chosen order for
the calculation and then return to the original order.

Put \(C_a=p_{T_a}(m)\), \(\nu_a=n_{T_a}\) for \(a=1,2\).
To pass from \(P_X\) to \(P_Y\), choose \(Z=X+\mu\nu_1\) by
\begin{align}
 P_Z(x)-P_X(x)&=-2\mu\nu_1\cdot(x-C_1),\notag\\
 \mu&=\frac{P_X(C_2)-P_Y(C_2)}{2\nu_1\cdot(C_2-C_1)}.
 \label{eq:pulse-center}
\end{align}
Thus the first two powers agree on the first cut. At the second
cut we impose equality only at \(C_2\), so
\[
 P_Y(x)-P_Z(x)=-2(Y-Z)\cdot(x-C_2).
\]
The room on either side of this cut will give the correct signs
on all the real sections.

To check the constants, approximating the path by its initial tangent
at equal arclength costs \(O(L^2/W)\) in position by integration.
Thus \(C_1,C_2,Y\) are at distances \(\alpha\ell,\beta\ell,\ell\)
along this tangent from \(X\), up to \(O(L^2/W+|d|)\) in position.
The denominator in \eqref{eq:pulse-center} is
\(2(\beta-\alpha)\ell+O(L^2/W)\), and the numerator is
\((2\beta-1)\ell^2+O(L^3/W+L|d|+|r_X^2-r_Y^2|)\).
Consequently
\[
 \frac{\mu}{\ell}=\frac{2\beta-1}{2(\beta-\alpha)}+o(1),
 \qquad
 r_Z^2=r_X^2+\mu^2-2\mu\nu_1\cdot(C_1-X).
\]
Here and below \(o(1)\) can be made arbitrarily small by the
fixed choices in the lemma. The fraction increases in each argument
and ranges from \(10/27\) to \(17/27\) on the original rectangle.
Since \(2(.33)-17/27>.03\), the formulas yield, with a fixed \(c'>0\),
\begin{equation}\label{eq:pulse-slack}
 r_Z^2\le\min(r_X^2,r_Y^2)-c'L^2,\qquad
 (Y-Z)\cdot\nu_2\ge .32\ell .
\end{equation}

The component of \(Y-X\) along the unit bisector of \(u_A,u_B\)
is \((J_{AB}+d)\cos(\angle(u_A,u_B)/2)\).
It has absolute value at most \(|\tau|\).
By \eqref{eq:pulse-cut}, both cut directions are within
\(O(\varepsilon h_2/g)\) of this bisector. Hence
\[
 |(Y-Z)\cdot u_{T_2}|
 \le |\tau|+O(\varepsilon Lh_2/g)
 \le C_{11}(\varepsilon+c_4/c_7)Lh_2/g .
\]
For a point \(x=p_j(t)\) on a real section in the original
\(|t-m|\le3g\) range, \((x-C_a)\cdot\nu_a\) is negative before
cut \(a\) and positive after it, of magnitude at least \(.9h_a\).
Indeed one may start at \(p_{T_a}(t)\), then integrate the tangents
over at least \(h_a\) at that parameter. The transverse component
has magnitude at most \(3g+|d|+1.01L<4g\).
At the second cut the normal product is at least \(.288\ell h_2\)
in absolute value, exceeding the transverse product if
\(4C_{11}(\varepsilon+c_4/c_7)<.288\cdot .99\). Choose
\(\varepsilon\) and then \(c_4\) accordingly. The first cut has
the exact sign by \eqref{eq:pulse-center}. Reverting to the
original order, assigning \(P_X,P_Z,P_Y\) successively therefore
assigns a minimum of the three powers on every real section in
the comparison range. Neither cut receives any marks.

\paragraph{Which intervals must stay empty?}
On section \(j\) reserve the open interval where \(Q_j(p_j(t))<0\)
in \([0,W]\), if nonempty. In particular we take this interval
\emph{after} forming \(Q_j\), even when \(r_Z^2<0\).
Outside \(|t-m|\le3g\) the three powers and \(S_j\) are positive
on every section. Indeed their centres are within \(O(L)\) of \(X\),
their squared radii at most \(g^2/4+o(L^2)\), and \(p_j(m)\) is
within \(1.01L\) of \(X\).

Write \(H(t)=(t-m)^2-r^2\), and let \(H_B(t)\) denote the right
side of \eqref{eq:pulse-blend}. In the comparison range
\begin{equation}\label{eq:pulse-loss}
 |H_B(t)-H(t)|\le 8fg(|d|+|b|)=o(fL^2).
\end{equation}
We compare each assigned power to these two functions, also on
intermediate angular sections. At such a section \(\phi\), write
\(s_\phi\) for the length already traversed on the \(m\)-path and
\(\rho_\phi(t)\) for the radius in the sector. Differentiating
with respect to unsigned angle in the forward direction gives
\[
 \frac{d}{d\theta}|p_\phi(t)-X|^2
 =2\rho_\phi(t)\int_0^{s_\phi} n(v)\cdot n_\phi\,dv
 \ \ge\ 1.98\rho_\phi(t)s_\phi ,
\]
since \(p_\phi(t)-p_\phi(m)\) is perpendicular to \(n_\phi\).
Thus \(P_X(p_\phi(t))\ge H(t)\).
Once \(s_\phi\ge .28\ell\), integration over the latter half of
this progress gives a gain \(\ge c''L^2\) in the comparison range.
Indeed the length there on the \(t\)-path is at least
\(s_\phi/2-6gL/W\). Reversing the path from \(Y\) gives the same
comparison against \((t-m-d)^2-r_Y^2\), with the gain whenever
\(s_\phi\le .72\ell\). The changes of progress and of the comparison
range by \(O(|d|L/W)\) and \(|d|\), respectively, leave a fixed
positive gain.

For the middle power, the projection of \(Z\) on any section has
parameter within \(C_{12}(L^2/W+|d|)\) of \(m\). In fact the
integrated tangents from \(X\) and the vector \(\mu\nu_1\) each
contribute \(O(L^2/W)\) in that transverse direction, and reversal
can change the base parameter by \(d\). Dropping the square of
the perpendicular distance yields, by \eqref{eq:pulse-slack},
\[
 P_Z(p_\phi(t))-H(t)
 \ge c'L^2-6C_{12}g(L^2/W+|d|)\ge c'L^2/2
 \quad (|t-m|\le3g).
\]

On its own section \(S_j(p_j(t))=H(t)\).
Thus a reserved interval for \(P_X\) is contained in the initial
gap, and one for \(P_Y\) in the actual final gap by
\eqref{eq:pulse-blend}. By \eqref{eq:pulse-loss} each is contained
in \emph{both} gaps when the gain applies. The middle choice always
gives containment in both. This works for arbitrarily small \(f\),
since the gain and the loss both carry the factor \(f\).
A fixed gap simply uses \(S_j\) throughout.

For an unpaired gap use its own diameter power from its end of
the pulse, with a small positive weight on the corresponding
stationary power, as above. The interval stays in that gap and
disappears by fraction \(1/10\) from its own end. Indeed at progress
\(s_\phi\) from that end the distance of the centre to the section
line is at least \(.99s_\phi\) by projection on \(n_\phi\).
At \(s_\phi\ge\ell/10\) this exceeds the radius, which is at most
\(3w\), by a fixed multiple of \(L\) for large \(K\).
The stationary power is bounded below by \(-9w^2\), so the
strict positivity persists with a small positive stationary weight.

The reserved intervals on a section are disjoint. Otherwise the
centres defining the two progress parameters would be \(O(g)\)
apart in parameter, by the preceding containments. Their progress
fractions would differ by \(O(g/W)\) by the subarc estimate.
An interval requiring only the initial list lies before fraction
\(.28\) and one requiring only the final list lies after \(.72\).
The unpaired intervals have still shorter ranges. Thus both would
be contained in distinct gaps of a common end list, a contradiction.

\paragraph{Strict exclusion and the remaining gaps.}
On a neighbouring real section \(j'\), in the common sector of
angle \(\theta\) and radius function \(\rho\), we have
\[
 S_j(p_{j'}(t))-S_{j'}(p_{j'}(t))
 =2\rho(m)\rho(t)(1-\cos\theta)>0 .
\]
Since the assigned active power on \(j'\) is minimal in the
comparison range and \(1-f>0\), we get
\(Q_j(p_{j'}(t))>Q_{j'}(p_{j'}(t))\) there. Farther away the
powers are positive. This proves strict exclusion of every mark
outside the corresponding open interval on the neighbouring section,
including when that interval is empty. For an unpaired gap the
active power stays the same and the stationary inequality again
suffices.

On every angular section of either incident sector,
\(S_j(p_\phi(t))\ge H(t)\) by the same cosine law.
The comparisons with \(H,H_B\) above therefore give nonnegative
power for the actual witness on both boundary arcs \(t=0,W\).
In particular every nonempty interval has two genuine circle
endpoints in the closed parameter range. The disk strictly misses
the third side and the portions of the paired legs beyond the strip.
Indeed a segment from an interior point of the chord to such a point
of the closed disk would have to cross a boundary arc in the open
disk, since the closed corner misses the third side. On the chord's
own line strict exclusion outside the closed chord is immediate.

Collect the parameters of all interval endpoints on all real
sections and both end lists. On each section install every collected
value outside its open reserved intervals. Each reserved chord
retains both endpoints. At \(A,B\) all the supplied gaps are
reserved, so no other value is installed there. Any remaining gap
contains no collected parameter in its interior, and its diameter
disk works on either side by the strict cosine inequality and
the same boundary-arc test. There are \(O(ps)\) collected values
and \(p+1\) real sections, as asserted.
\end{proof}

\subsection{Closing the seam}

\begin{proof}[Proof of Proposition~\ref{prop:pulse}]
We first distribute the required displacement \(w\) over the
blocks. We then choose one physical list that gives the two end
lists of the circuit. The short gaps at its ends allow us to
change the number of marks on either lip.

\paragraph{Available displacements.}
Choose \(C_0>C\), and take \(K\) as in Lemma~\ref{lem:pulse-pair}.
Call a pulse large if \(L_i\ge Kw\) and small otherwise.
For a single step and a pulse, respectively, allow displacements
in the decreasing parameter direction up to
\[
 m_i=
 \begin{cases}
 C_0L_i^2\mathcal D,&p_i=1,\\
 \max(0,J_i+C_0L_i^2\mathcal D/p_i),&p_i>1 .
 \end{cases}
\]
Their sum is at least \(w+(C_0-C)E'\mathcal D>w\) by
\eqref{eq:pulse-budget}. Furthermore \eqref{eq:pulse-J} gives
\begin{equation}\label{eq:pulse-small}
 \sum_{\text{small}}|J_i|\le C_3K^2w^2\mathcal D=o(w)
\end{equation}
since \(1/\min_j\lambda_j\le D_i\) and \(w\mathcal D=\eta w/g\).
The large pulses alone therefore allow at least
\(w-CE'\mathcal D-o(w)>w/2\).

Take \(.95<\gamma<1\) so close to one that the reduced bounds
\(\gamma m_i\) still sum to at least \(w\). Allocate
\(0\le a_i\le\gamma m_i\) with sum \(w\), filling the positive
large-pulse allowances first, in any order. Distinguish one such
pulse \(i_*\) with \(a_{i_*}=\gamma m_{i_*}\), if possible.
Otherwise the first large pulse alone provides \(w\), and we
distinguish it. An unused block always copies its list unchanged.

Call a small pulse \emph{alternating} if
\(J_i>C_0L_i^2\mathcal D/p_i\). Thus
\[
 A_{\mathrm{alt}}:=\sum_{\text{alternating}}a_i
 \le 2\sum_{\text{small}}|J_i|=o(w).
\]
On a used large or alternating pulse take
\[
 d=-m_i,\qquad f=a_i/m_i<1
\]
for the moving gaps in Lemma~\ref{lem:pulse-pair}. The required
bound for \(\tau\) holds since \(C_0g\mathcal D=C_0\eta\le c_4\).
In particular we retain strict exclusion even at the largest
allocation. Also \(gm_i/L_i^2\le C_3g/W+C_0\eta\) on these
pulses, so \(m_i=o(g)\) and on alternating pulses \(m_i=o(w)\).

\paragraph{The physical list.}
Start with the marks
\[
 0,\ w,\ 2w,\ 3w,\quad
 X_0=4w,\ X_1,\ldots,X_{2M+1}=W-3w,\quad
 W-2w,\ W-w,\ W,\ W+w .
\]
Use equal spacings in \([g/3,g/2]\) between the \(X_r\).
An odd number of such gaps exists since
\([2(W-7w)/g,3(W-7w)/g]\) has length greater than two.
Insert the requested lip marks. Read the initial list on
\([0,W]\), and the final list on \([w,W+w]\) after subtracting
\(w\). Thus all \(X_r\) must move down by \(w\).
Keep the two lists on the shelves \([0,2w]\) and
\([W-2w,W]\) fixed until \(i_*\), where they switch to their
final forms. The short interval between a shelf and the nearest
\(X_r\) will be called a cap. Initially the left cap has an extra
mark at \(3w\). Finally the right cap has one at \(W-3w\).
Figure~\ref{fig:seam} shows why this changes the parity of every
intermediate index.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.65cm,y=1cm,font=\small]
\foreach \y/\s in {0/0,-1.35/1}{
\draw[thick] (\s,\y)--(15+\s,\y);
\draw[sea,very thick] (\s,\y)--(2+\s,\y) (13+\s,\y)--(15+\s,\y);
\foreach \x in {0,1,2,13,14,15}{\fill[sea] (\s+\x,\y) circle (1.9pt);}
\foreach \x in {4,6.66,9.33,12}{\fill (\x,\y) circle (1.8pt);}}
\foreach \x/\i in {4/0,6.66/1,9.33/2,12/3}{
\draw[thin,dashed,gray] (\x,-.1)--(\x,-1.25);
\node[above] at (\x,0){$X_{\i}$};}
\fill[rust] (3,0) circle (2pt) node[above]{$3w$};
\fill[rust] (13,-1.35) circle (2pt) node[below]{$W-3w$};
\node[above] at (0,0){$0$};
\node[above] at (15,0){$W$};
\node[below] at (1,-1.35){$0$};
\node[below] at (16,-1.35){$W$};
\end{tikzpicture}
\caption{Two readings of one physical list, aligned at the same
physical points. The lower parameter origin is shifted by $w$.
With four central marks, the indices of $X_0,\ldots,X_3$ counted
from the inner end of the left shelf change from $2,3,4,5$ to
$1,2,3,4$. The extra mark changes sides. Each row uses its own coordinate on $[0,W]$, with $W=15w$ in the drawing.}
\label{fig:seam}
\end{figure}

Number the marks from \(2w\) to \(W-2w\), starting at zero. There
are \(2M+2\) central marks and one extra cap mark, hence \(2M+4\)
gaps. This count stays fixed through the switch, even if the lips
have different numbers of requests. At an alternating
pulse displace these marks in order by
\[
 0,-2a_i,0,-2a_i,\ldots,0 .
\]
The two inner shelf endpoints stay fixed. Each intervening gap has one
moving endpoint, so its centre moves by \(-a_i\) and its half-length
changes by \(\pm a_i\). Take \(b=\pm m_i\) on a used alternating
pulse. The estimate for \(gm_i/L_i^2\) gives the bound on \(b\)
in \eqref{eq:pulse-motion}. We check the spacing below.

Except for these alternating pulses and \(i_*\), move every
\(X_r\) by \(-a_i\). At \(i_*\) move \(X_r\) by
\begin{equation}\label{eq:pulse-parity}
 -a_{i_*}+(-1)^r B,\qquad
 B=\sum_{\substack{i>i_*\\\text{alternating}}}a_i
   -\sum_{\substack{i<i_*\\\text{alternating}}}a_i .
\end{equation}
To check the sign, sum in traversal order. Let \(T_j=\sum_{i\le j}a_i\)
and let \(A_j\) be the part on alternating pulses. The index of \(X_r\)
changes from \(2+r\) to \(1+r\). Thus on an alternating pulse its
displacement differs from \(-a_i\) by \((-1)^ra_i\) before the
switch and by \(-(-1)^ra_i\) afterwards. At the switch the correction
changes \(A_{i_*-1}\) to \(A_{i_*-1}+B=A_{\mathrm{alt}}-A_{i_*}\).
Hence after block \(j\) the position is
\[
 X_r-T_j+(-1)^r
 \begin{cases}
 A_j,&j<i_*,\\
 A_{\mathrm{alt}}-A_j,&j\ge i_*.
 \end{cases}
\]
In particular it finishes at \(X_r-w\). At the switch the two
corrections on a central gap cancel at its centre, while its
half-length changes by \((-1)^{r+1}B\) for the gap starting at
\(X_r\). Thus \(b=(-1)^{r+1}B/f\). If \(B\ne0\), an alternating
pulse received a positive allocation. All available large pulses
were filled first, so \(f=\gamma>.95\). By \eqref{eq:pulse-small},
\[
 g|b|\le (2C_3/.95)K^2w^2\eta
 \le (2C_3/.95)L_{i_*}^2\eta .
\]
This is within the radius allowance for small \(\eta\).

At every used large pulse leave both caps and their adjoining
shelves unpaired. Before \(i_*\), reset the extra mark to the
midpoint of its outgoing cap. At \(i_*\) and every later used
large pulse \(i\), place it in the right cap at the outgoing
midpoint plus \(2\sum_{s>i,\ {\rm alternating}} a_s\).
The extra mark has index \(1\) before the switch and \(2M+3\)
afterwards. Both neighbours stay fixed on an alternating pulse,
so its offset decreases by \(2a_i\). On all remaining blocks
preserve the offset from the midpoint, moving the mark by at most
\(a_i/2\). The offset set at the last used large pulse is therefore
exhausted exactly. The final right cap runs from \(W-4w\) to
\(W-2w\), with midpoint \(W-3w\) as required.

The cap widths differ from \(2w-T_j\) and \(w+T_j\) by at most
\(A_{\mathrm{alt}}\). Since \(0\le T_j\le w\), both widths lie
between \(w-o(w)\) and \(2w+o(w)\). The extra mark stays
within \(2A_{\mathrm{alt}}\) of its midpoint.
Every cap gap has length at least \(.45w\), and each cap and its
shelf together have width at most \(6w\).
The broad spacings stay between \(.30g\) and \(.51g\).
These estimates give \(r\ge10(|d|+|b|)\) on alternating pulses
since \(m_i=o(w)\), and on the matched large-pulse gaps since
\(m_i=o(g)\) and \(|b|=o(g)\). Thus all uses of
Lemma~\ref{lem:pulse-pair} are justified.

\paragraph{The direct diameter comparisons.}
For a single step each mark moves by at most
\(a_i\le C_0L_i^2\mathcal D\). For a remaining small pulse each
moves by at most
\(a_i\le2C_0L_i^2\mathcal D/p_i=o(w)\).
In the latter case interpolate each mark separately. At its entering
parameter \(t\) keep only steps with radius \(\rho_j(t)\ge W/10\)
and distribute its displacement in proportion to
\((\theta_j\rho_j(t))^2\) on these steps, where \(\theta_j\)
is the step angle. The discarded length is at most
\((W/10)(2L_i/W)=L_i/5\). The retained squares therefore sum
to at least \((.79L_i)^2/p_i\) by Cauchy's inequality.
The small motion preserves order and the gap bound \(g\), by the
spacing margins just proved and the fixed shelves. Each retained
radius stays within a factor two of its entering value. Thus on a
step of angle \(\theta\) each mark of radius \(z\) moves by an
amount \(\Delta\) satisfying
\[
 g|\Delta|\le C_{13} C_0\eta\,\theta^2 z^2
\]
at either end. This holds also on a single step since all radii
there are comparable to the middle radius by the reach bound.

Test such a mark against the diameter of a gap with radii
\(\alpha<\beta\) on the opposite leg. Its power is
\[
 (z-\alpha)(z-\beta)+(1-\cos\theta)z(\alpha+\beta).
\]
If the product is negative, its magnitude is at most
\(g|\Delta|\), since the partner mark lies outside the open gap
and \(\beta-\alpha\le g\). In that case the second term is at
least \(2\theta^2z^2/\pi^2\), so the power is strictly positive
for small \(\eta\). Otherwise positivity is immediate.
The same test at the two boundary parameters over all intermediate
angles gives the boundary-arc exclusion as before.

Each block boundary carries \(O(1+W/g+S)\) marks. The price on
each block is \(O(p_i^2(1+W/g+S))\), and
\(\sum_i p_i^2\le k+(\sum_{p_i>1}p_i)^2=O(n)\).
One section has \(O(p_i(1+W/g+S))\) marks by
the count of collected values and the direct comparisons.
Since \(p_i=O(\sqrt n)\), this gives the asserted section bound.
At the common seam the two readings are restrictions of one
physical list and both sides use diameters. This proves the
proposition.
\end{proof}

\section{Simultaneous placement}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Lemma~\ref{lem:select}, then make the cuts and changes of starting
section from Proposition~\ref{prop:pure}. Use Proposition~\ref{prop:simple}
on all simple strips, including those just cut off. At this stage choose
only the guards and the geometric subdivisions. Include the two portions
left by a change of starting section as strips on which the list is
copied exactly. Pull their required lip marks back to the original
lips. Each such change takes place inside one selected strip and requires
only a single transfer of its lists. The old crossing retained on
the seam is $[w,W]$. At the new starting section the two lips occupy
$[0,w]$ and $[W-w,W]$ in that section's old coordinate.

In each acute corner consider the open radial intervals swept out by
the steps of these pieces. They are disjoint and occupy the same ranges
on the two legs. Write $E$ for their complement in $[0,\lambda_v]$.
Install the two boundary paths of every piece, including all endpoints
of those open intervals on both legs. Install the guards and the
original vertices and contacts. Our only copying requirement outside
the strips is that for $r\in E$ a mark at radius $r$ on one leg be
matched by one on the other.

There are $O(n)$ pieces and $O(n)$ guards in all by
Lemma~\ref{lem:select} and Propositions~\ref{prop:simple}
and~\ref{prop:pure}. The boundary paths cost $O(n^2)$ marks,
only $O(n)$ per coarse edge. We count separately the incidences
that can require an exterior copy. An incidence specifies a physical
mark, a bank and an acute corner there whose radial complement $E$
contains the mark's radius. Count coincident marks only once in each
such corner. The vertices contribute $O(n)$ incidences by the sum
of the degrees. Each contact belongs to at most two corners per
bank. The contacts, guards and endpoints of end sections therefore
also contribute $O(n)$.

Every remaining mark is internal to a boundary path. Taking
one-sided limits gives its two partners, one in each bank, so it
requires no copy. Nor can this mark be strictly inside another end
section. On the same side of the mark along its edge a swept interval
abuts it in each bank, and an interior end hit would overlap one of
these intervals. Coincidences with end endpoints were already counted.
At an interior point of a coarse edge, at most one section per bank
can contain the point in its interior, or at most two can end there,
one from each side, by disjointness in that bank.

Launch one path from each incidence missing its partner. Install
the copy and continue on the other bank until a stop, a repeated
directed point or a closed selected section. There is no branching
at a regular crossing, since the incoming arc supplies the partner
on that bank. At an atom endpoint or boundary hit every other missing
incidence was counted among the starts. A first arrival in an open
section must be at an exposed end. Indeed, at an internal section
the incoming arc would already be inside the strip by reversibility.
The same holds in the open overlap of a pure return, where both
banks are occupied. Each path therefore adds at most one new physical
end value. Lemma~\ref{lem:select} bounds the intervening regular path
by $O(n)$ steps and $O(1)$ visits to any fixed edge. The $O(n)$ starts
thus cost $O(n^2)$ marks, $O(n)$ per edge, and add $O(n)$ requests.

Now read the union of all marks on each physical end interval, in
both coordinates wherever two ends overlap. This includes guards
of either piece and all requests. A mark can enter only a bounded
number of end lists, by the same bank count. For a changed starting
section carry the lists along the two transfer portions. The new
lips are internal to the original visits, so no other input is needed
there. Thus the total additional list size is $O(n)$. Fill the
pieces by the two propositions. Their bounds give $O(n^2)$ marks in
total and $O(n^{3/2})$ on each edge. For the pure pieces use
$\sum(B+S)=O(n)$ and the bounded number of visits per piece.
No interior choice can change an exposed list, and no reserved chord
ever has to be subdivided later.

A gap on either bank is in a single corner. In an acute corner it lies
in a selected range or its open interval lies in $E$, because all range
endpoints are marked. In the latter case \eqref{eq:power} and the exact
copying on $E$ give strict diameter exclusion. The corresponding
intervals on the two legs ensure that no newly inserted internal mark
can violate this assertion. In a nonacute corner the same test is
automatic. The closed diameter disk of a radial gap lies in the
closed corner disk, so it misses the third side. At ends every incidence uses the same diameter disk.
Internal sections have a common witness by construction. Thus
Lemma~\ref{lem:lift} applies.

Delete the added marks off the prescribed edges. The witnesses for
the remaining prescribed gaps persist. Each exposes exactly the lifted
edge on the lower hull, so every Delaunay triangulation contains it.
Finally, move the remaining added points slightly along their edges,
preserving order. Project each old centre onto the perpendicular
bisector of the moved gap. The disks vary continuously, and the
finitely many strict inequalities persist. In particular all the
interpolation parameters may be chosen rational.
\end{proof}

\section{Concluding remarks}
Can we retain strict witnesses in Theorem~\ref{thm:main} with $O(n)$
points on each edge? Even a single edge can require $\Omega(n)$
points by \eqref{eq:transfer}. Our construction copies lists even
where few values matter. A linear bound per edge would give $O((m+1)n)$ vertices
for a plane graph with $m$ edges and many isolated vertices.
Theorems~\ref{thm:lines} and~\ref{thm:main} give this total for
$m=O(\sqrt n)$ and $m=\Omega(n)$ respectively. Can one attain
it in between? Can a quadratic refinement of rational data always
be written with polynomially many bits per coordinate?

\section*{AI statement}
OpenAI GPT-6.3 Astra, Anthropic Claude Fable 5.2 and Google Gemini 4
Carbon assisted with the proofs, review and revision.
The author takes
full responsibility for all mathematical results and the contents of
this manuscript.

\appendix
\section{Why diameter disks can cost more}\label{sec:compare}

The freedom to move the centre of a witness in
Theorem~\ref{thm:main} changes the worst-case order.  A related
question asks for sites whose ordinary point Voronoi diagram
contains the prescribed segments.  Both restrictions below force
more than quadratic size.  Bishop \cite[Theorem~1.1 and Corollaries~1.5--1.6]{B} gives
an $O(n^{5/2})$ upper bound for nonobtuse triangulations, Gabriel
triangulations and Voronoi coverage.

A finite set of distinct sites \emph{covers} a segment by its
Gabriel graph if the union of the edges of that graph contains the
segment.  The edges join pairs with empty open diameter disk.
For Voronoi coverage the segment must lie in the set of points
with at least two nearest sites.  Write \(\log^* n\) for the
number of base-two logarithms needed to reach a value at most one.

\begin{theorem}\label{thm:compare}
For every sufficiently large \(n\) there is a straight-line plane
graph on \(n\) vertices in an integer square of side \(O(n\log n)\),
consisting of disjoint segments and at most one isolated vertex,
for which coverage of all segments by a Gabriel graph or by
the edges of a point Voronoi diagram requires
\(\Omega(n^2 2^{\log^* n})\) sites.  Every conforming nonobtuse
triangulation of the same graph requires at least this order of
vertices and triangles.
\end{theorem}

Thus the answer to the nonobtuse part of Open Problem~1 in
\cite{Hand} is negative, as are the answers to Conjectures~12
and~14 of \cite{plans}.  For the last assertion of the
theorem, every edge of a nonobtuse triangulation is Gabriel.
Indeed, its open diameter disk excludes the opposite vertex of
each adjacent triangle.  The corresponding plane through the
lifted edge therefore supports its two triangles from below.
This gives convexity of the interpolation of squared norm as
in Lemma~\ref{lem:lift}, so the same plane supports it globally.
Each triangle accounts for at most three vertices.

The distinction between angle and separation already matters for
rectangles. The bound in \cite[Theorem~1]{Al}, read as uniform for a
fixed minimum angle, would give linear Voronoi coverage. Consider
a unit-wide stack of $k$ strips of height $k^{-2}$ capped by $k$
squares of side $1/k$ in one row. Split at every T-junction, allowing straight angles on the resulting faces. The graph
has $O(k)$ edges and minimum angle $\pi/2$. Every open rectangle
contains a site, since the open cell of a point with unique nearest
site is convex, contains that site and cannot cross a covered side.
The sites in the squares put every point of the stack within $3/k$
of a site. In each strip almost every point must use a site in that
strip. Projection onto the horizontal axis therefore gives at least
$k/6$ sites per strip. A uniform linear estimate would need further
geometric hypotheses.

\subsection{A common distance estimate}

Let \(D\) denote distance to the site set.  At a point \(p\)
of a covered segment, either closed half-plane bounded by its
line contains a nearest site.  For Gabriel coverage there is
even one on the line.  Indeed \(p\) belongs to a collinear
Gabriel edge by finiteness and closure, and the open disk about
\(p\) reaching its nearer endpoint lies inside the open diameter
disk.  For Voronoi coverage approach an interior \(p\) from the
chosen side by points with a unique nearest site.  Pass to a
subsequence with constant site.  If this site were on the
opposite open side, the segment to it from a nearby point would
meet the covered segment while lying in an open convex cell.
Endpoints follow by limits.

To force a site near a specified point, centre a square of
half-side \(a\) there and prescribe the middle half of each side.
Among the four side midpoints choose one minimizing \(D\), say
\((0,a)\) in centred coordinates.  A nearest site \(s\) there
has \(s_y\le a\) if chosen on the inward side.  Comparing its
distance to the two midpoints \((\pm a,0)\) gives
\(|s_x|\le s_y\).  Hence the centre has distance at most
\(\sqrt2 a\) from the site set.

We next copy a bound on \(D^2\) from one point of the horizontal
axis to its reflection in \(x=c\).  A fan of radius \(R\le1\)
has apex \(o=(c,h)\), \(0<h<1\).  Its \(k+1\) spokes run from
\(o\) to successive division points on the upper half of the
boundary of the square of half-side \(R\) centred at \(o\).
Use \(k\) equal steps from the right midpoint to the left,
with \(k\ge4\) a power of two.  The angular increments \(\theta\)
sum to \(\pi\) and are at most \(4/k\).  A lower fan is the
reflection in the horizontal axis.  We shorten all spokes at
the apex, retaining the radii used in the comparison.

Suppose \(D(o)\le h\).  At a radius \(0<r\le R\) retained on every spoke, on successive
spokes let \(p=o+ru\), \(q=o+ru'\).  Choose a nearest site
\(s\) at \(p\) on the side towards \(q\).  Then
\(|s-o|\le2r+h\) and
\[
 D(q)^2-D(p)^2\le 2r(s-o)\cdot(u-u')
       \le 2r(2r+h)(1-\cos\theta).
\]
The component normal to the first spoke contributes nonpositively.
Sum in either direction and take vertical steps of length \(h\)
between the extreme spokes and the axis.  Since \(D\) is
1-Lipschitz and bounded by \(1+2h\) at these points,
\begin{equation}\label{eq:compare-fan}
 |D(c+r,0)^2-D(c-r,0)^2|\le A r^2/k+C h
\end{equation}
for absolute constants, for example \(A=32\pi\).  We use
\(D(x,y)\) for \(D((x,y))\).

\subsection{Doubling the number of intervals}

First work on \([-1,1]\) with operations \(x\mapsto2c-x\)
on intervals \([c-R,c+R]\), charging \(A(x-c)^2/k\).
Each interval belongs to one of two families, upper and lower,
and intervals of one family are pairwise disjoint.  The size
\(N\) is the number of starting points plus the sum of \(k+2\)
over operations.  We want \(M\) pairwise disjoint target
intervals \((x-\tau_x,x+\tau_x)\), each with a word of operations
taking some starting point to \(x\) at cost at most
\(\tau_x^2-\sigma\).  Let \(L\) bound the word lengths plus two.
Initially the only starting point and target centre are zero,
\(\tau_0=1/4\), \(N=M=1\), \(\sigma=1/16\), \(L=2\).

At depth \(d\), choose the least power of two
\(k\ge100 A L/\sigma\), then set
\[
 K=\max\{2,\lceil(d+2)^2(k+2)/N\rceil\},\quad
 t_j=4^{-j},\quad \delta_j=t_j/4,\quad
 T_j(x)=t_j+\delta_j x\quad(1\le j\le K).
\]
Copy the old upper operations by \(T_j\), the old lower ones by
\(-T_j\), and put all these copies in the new lower family.
Their intervals are disjoint since all \(2K\) images of
\([-1,1]\) are disjoint.  The sole new upper operation is
reflection about zero on \([-1,1]\) with parameter \(k\).

Keep the starting points only in the positive copies.  Each old
value \(u\) now has two representatives \(\pm T_j(u)\).
Before applying an old operation, change sign if needed to reach
the copy where it is available.  At the end choose either output
sign.  The copied operations cost \(\delta_j^2\) times their old
cost.  There are at most \(L\) sign changes at radii at most
\(5\delta_j\), costing together at most \(\delta_j^2\sigma/4\).
Thus both images of each old target work, with half-width
\(\delta_j\tau_x\).  The slack is at least
$3\delta_j^2\sigma/4\ge 2^{-4K-5}\sigma$, and the new word length
is at most $2(L-2)+1$. The target intervals stay in $[-1,1]$.
The new data are
\[
 M'=2KM,\qquad N'=KN+k+2,\qquad L'=2L,\qquad
 \sigma'=2^{-4K-5}\sigma .
\]
In particular \(M_d/N_d\gtrsim 2^d\), since each step multiplies
this ratio by at least \(2/(1+(d+2)^{-2})\).

The growth rate of \(N_d\) matters.  As \(K\le N'\) and
\(N'\ge2N\), the sum of the \(K\)'s through depth \(d\) is
\(O(N_d)\).  Hence \(\log_2(1/\sigma_d)=O(N_d)\).
All interval data, starting points and intermediate values in
the chosen words are dyadic with a common denominator of at
most \(2^{O(N_d)}\), since a step adds at most \(2K+2\)
denominator bits.  The choices of \(k,K\) and \(L_d=2^{d+1}\)
give \(N_{d+1}\le 2^{C_0 N_d}\) with fixed \(C_0\ge1\).

\subsection{Realization and counting}

Freeze a depth and erase each use of an operation at radius zero.
Draw all fans at common dyadic height \(h\) above or below the
axis, with \(h\) a sufficiently small constant times \(\sigma/L\)
up to a factor of two.  For an upper apex \(o\) put the four
short sides described above at centre \(o-(0,2a)\), with
\(a<h/16\), and reflect this choice at a lower apex.  This
ensures \(D(o)<h\).  For each starting abscissa \(b\) put four
more short sides at centre \((b,h/4)\), giving \(D(b,0)<h\).
Choose \(a\) dyadic smaller than a quarter of every fan radius
and every positive starting-point separation as well.
Truncate the spokes by deleting the same small dyadic fraction
at the apex, less than half the smallest positive radius used
in any word, since spoke lengths are at most two.  All segments
are now disjoint.  The four sides near an apex lie strictly
between its fan and the axis, inside its horizontal extent and
above the starting-point markers for an upper fan.  Applying
\eqref{eq:compare-fan} along each word gives
\[
 D(x,0)^2\le h^2+\tau_x^2-\sigma+CLh
             \le \tau_x^2-\sigma/2 .
\]

All small dyadic choices can be made within a factor of two
of their stated upper bounds.  The square divisions cost
\(O(\log k)\) bits per fan in addition to the interval data,
and the truncation fraction needs \(O(N)\) bits by the same
dyadic bound on the tested radii.  Hence a power-of-two dilation
\(S\le 2^{C_1 N}\) makes every endpoint and target integral, with
\(Sh\ge64\) and \(S\sigma\ge40\).

Take \(d\) maximal with \(N_d\le c\log_2\log_2 n\), where
\(c>0\) is small enough that \(S\le\log_2 n\).  Then
\(d\ge\log^* n-O(1)\).  Indeed if \(T_0=1\),
\(T_{i+1}=2^{T_i}\), induction gives
\(N_d\le T_{d+b}/(2C_0)\) for fixed large \(b\), since
\(\sqrt{T_{i+1}}\le T_{i+1}/(2C_0)\) for \(i\ge b\).
Now \(\log_2\log_2 n<N_{d+1}/c\) proves the claim.

Place \(J=\lfloor c' n/N_d\rfloor\) dilated copies at integer
horizontal translations separated by \(10S\), placing the copies
and all their translated target intervals inside
\(0<x<W\) with \(W=O(JS)\) integral.  For \(m=\lfloor c'n\rfloor\)
put \(H=W+m+2\) and add the \(m+1\) parallel segments
\[
 [(-j,0),(2H-j,2)],\qquad 1\le j\le m+1.
\]
They have height \((x+j)/H\) between zero and one on
\([0,W]\) and miss all earlier segments.  At a translated,
scaled target abscissa \(X\) the row point \(p\) satisfies
\[
 D(p)^2\le S^2(\tau_x^2-\sigma/2)+2S+1<S^2\tau_x^2
\]
by the vertical displacement bound and \(\tau_x\le1\).

For Gabriel coverage a nearest site on the row line has
abscissa inside the scaled target interval.  For Voronoi
coverage approach \(p\) from the open strip between this row
and the next, for \(j\le m\), using nearby points with unique
nearest sites.  By the strict inequality their sites have
abscissae in the same target interval.  The segments to these
sites lie in open cells and stay within \(0<x<W\).  They
cannot meet either covered row, so the sites lie strictly
inside the strip.  Distinct rows or strips and disjoint target
intervals therefore require at least
\[
 m J M_d\gtrsim n^2 M_d/N_d\gtrsim n^2 2^{\log^* n}
\]
sites in either model.  Each copy uses \(O(N_d)\) endpoints.
Taking \(c'\) small leaves room to pad to exactly \(n\) vertices
with distant disjoint unit segments and at most one isolated
point.  The integer square needed has side \(O(W+n)=O(n\log n)\).
\hfill\(\square\)

\section{Prescribed segments with crossings}\label{sec:cross}

Every proper crossing must become a vertex. Adding the crossings
before applying Theorem~\ref{thm:main} costs $O((n+m^2)^2)$ vertices.
We save a factor by counting the distinct lines a path can cross
before returning.

\begin{theorem}\label{thm:lines}
For \(n\) distinct points with a hull of positive area and at most
\(m\) prescribed pairs, \(0\le m\le\binom n2\), the worst-case
minimum total number of vertices in a conforming Delaunay
triangulation is
\[
 \Theta\big((m+1)n+m^3\big).
\]
All added points in the upper bound may lie on the prescribed
segments, with every gap on a prescribed segment having a strict
diameter witness.

In particular the sharp order for all pairs is \(\Theta(n^6)\).
One marking of this size works for every subfamily. Retain the
original points and all marks on the chosen segments, and delete
any subset of the other marks. Every Delaunay triangulation of the
remaining points conforms to the chosen segments.
\end{theorem}

\subsection{Marking an arrangement}

\begin{proposition}\label{prop:line-marking}
Clip \(M\) distinct lines to a convex polygon, retaining only lines
that meet its interior. Let \(N\) count the polygon vertices and
any prescribed marks on the lines or boundary. One can mark the
arrangement, including all crossings and the polygon boundary, with
\(O((M+1)(N+M^2))\) points so that every gap has a strict diameter
witness.
\end{proposition}

\begin{proof}
Write \(T=N+M^2\). The total number of incidences is \(O(T)\),
since each line has two boundary hits and a junction of \(d\ge2\)
lines accounts for \(\binom d2\) pairs. We replace the corners
of Section~\ref{sec:return} by pairs of side intervals in the convex
cells of this arrangement.

\paragraph{Pairing two intervals.}
Merge collinear sides of a cell, keeping their marks. Let $d_i$ be
signed distance to side $i$, positive inside, and $v_i=\nabla d_i$.
The largest inscribed disk tangent at an interior point $x$ of
side $i$ has centre $x+rv_i$ and radius
\[
 r=\min_{j\ne i}\frac{d_j(x)}{1-v_i\cdot v_j},
\]
since each $d_j(x+rv_i)$ must be at least $r$. A minimizing $j$
gives the second contact $x'=x+r(v_i-v_j)$, with the same maximal
disk. This pairs open side intervals reversibly, preserving radius
from the wedge apex or, for parallel sides, tangential coordinate.

An interval ends at a corner or at a disk with at least three
contacts. Mark all such contacts. In an $s$-sided cell, the regions
where each $d_i$ is least form $s$ convex polygons. Triple minima
are isolated since three distinct unit gradients are noncollinear,
and each tied gradient has a sector by strict convexity of the unit
circle. Euler's formula bounds the sum of valences by $O(s)$,
hence the total number of marks by $O(T)$.

Every nondegenerate end chord survives in any Delaunay triangulation
of the boundary marks, even after further boundary insertions.
Indeed its disk of centre $c$ and radius $r$ exposes a lower face on
the contacts. At a nearby centre $c+u$ with just sides $i,j$ closest,
$v_i\cdot u=v_j\cdot u$ is strictly least among the sides tangent at
the limit, since $d_k(c+u)=r+v_k\cdot u$ there. Thus exactly their
two contacts maximize the scalar product with $u$ among $c-rv_k$,
exposing the chord.

The paired intervals and end chords enclose a trapezoid or triangle.
Its interior is swept by the parallel chords joining paired points.
Two such chords from different pairs cannot cross. If we install
their four endpoints, both chords are forced into the same Delaunay
triangulation by their two-contact disks. Nor can the chords
coincide, by uniqueness of the pairing. Thus the open sweeps are disjoint.
The triangle adjoining a gap has its third vertex on the paired
side. Strict diameter exclusion there suffices by convexity from the
middle of the gap as in Lemma~\ref{lem:lift}, which also joins the
cells. Nonacute wedges need no transfers by \eqref{eq:power}.
For parallels the power is the product of signed tangential differences
plus the squared separation.

\paragraph{Selection by line.}
Transfer along the straight contact chords of acute wedges and
parallel pairs. Write \(p_0,\ldots,p_k\) for successive crossings
and \(n_i\) for the unit normal pointing into the next cell.
Within step \(i\), from \(p_i\) to \(p_{i+1}\), we have
\begin{equation}\label{eq:line-chord}
 p_{i+1}-p_i=r_i(n_i+n_{i+1}),\qquad
 \theta_i=\angle(n_i,n_{i+1})<\pi/2 ,
\end{equation}
where \(r_i\) is the inscribed radius. The transverse unit vectors
\(u_i\), with \(Ju_i=n_i\), transport the parameter by isometry.
Split physical edges into atoms at the marks of both banks. Stop
at a polygon boundary, an atom endpoint or a nonacute wedge.

Use the directed \emph{line} to detect a repetition, but the
physical atoms to continue the path. Consider every itinerary
whose end crossings have the same line and normal, with no other
repeated directed line. There are \(2M\) directed lines, so
\(k\le2M\) and each line occurs at most three times. Enlarge the
parameter interval to the full open interval \(I=(a,b)\) on which
the prescribed atoms and banks are visited. The end atoms may differ.
Zero translation gives a literal period, since at a regular point
the line and normal determine the bank.

For a nonzero translation choose the coordinate so the ends have
coordinates \(t,t+w\), with \(w>0\). The only possible intervening
visit to their line has reversed normal and coordinate \(c-t\).
Equality to either end would identify an open crossing with its
reverse. The path between them would retrace itself, forcing either
opposite normals at the middle crossing or a chord of zero length.
Hence the order is constant on \(I\). In the middle order
\(2b\le c\le2a+w\), so \(c-I\) lies between the end intervals.
In either outer order it misses both as well. A shared internal
crossing therefore determines the path between consecutive hits of
\(I\cup(I+w)\). With equal directions it identifies the parameters
and visits. Opposite directions would interchange the ends and
require \(t=t'+w\) and \(t'=t+w\). Together with disjointness of
the contact chords this proves embedding.

At a limiting parameter some visit reaches an atom endpoint by
maximality. Record its physical edge, the atom endpoint, the bank
and the side of approach. There are \(O(T)\) such records by the
incidence count, even at concurrent lines. Keep a widest itinerary
per record and trim by current width as in Lemma~\ref{lem:select}. The visit
maps are isometries, so each deletion still leaves at most one
interval and every deleted parameter hits a permanent closed
section. To see the exterior bound, take \(2M+1\) consecutive
interior crossings with \(2M\) spare crossings on each side.
A closest repeated directed line supplies one of our itineraries.
Unless it closes a period, at its recorded visit the path also lies
in the widest representative, which fits within the spare crossings
in both directions. It thus hits a selected section within \(O(M+1)\)
steps. This gives \(O(T)\) strips. When the open end intervals
overlap, their atoms agree, so we can split into simple and pure
strips exactly as in Section~\ref{sec:return}.

The directions \(n_i\), lifted by successive signed acute turns,
span at least \(\pi\). Between crossings of the starting line
in the same direction there must be a reverse crossing, since
the entire clipped line is present and open chords lie inside
cells. This argument applies on an open parameter path, and the
directions are independent of the parameter.

\paragraph{Costs for a single strip.}
Put \(h_i(t)=|p_{i+1}(t)-p_i(t)|\). For nonparallel sides this
is \(2\sin(\theta_i/2)\rho_i(t)\), where \(\rho_i(t)\) is the
wedge radius, affine of slope \(\pm1\). For parallel sides
\(h_i\) is the constant separation. Define
\[
 E=\min_{0\le t\le W}\sum_i h_i(t)^2,\qquad
 A=\sum_i(1-\cos\theta_i),\qquad
 e=R^2/E,\qquad a=1/A ,
\]
where \(R\) is the diameter of the crossings at a minimizing
parameter. Then \(R\ge w>0\), and \(a,e=O(k)\) by the angular
span and Cauchy's inequality.

Count the compulsory end marks and any simple strips split off
as a cost \(B\). With \(S\) extra requests the marking itself uses
\(O((M+1)(B+S))\) points, apart from the split-off strips.
For a simple strip we can take
\[
 B=O(1+W/\sqrt E).
\]
Carry a grid of spacing at most \(\delta\sqrt E\), including
\(0,W/2,W\), unchanged. Send each incoming parameter to a nearest
grid value in its own half at the other end, in either direction.
Distribute the shift in proportion to \(h_i^2\) evaluated at
the outer endpoint of that half. Every wedge radius in the half
is at least half its reference value by affinity and nonnegativity.
The possible negative product in \eqref{eq:power} is bounded by
the shift in the step times the grid spacing, at most
\(\delta^2 h_i^2\) in reference values. The positive angular
term for an intruder is at least \(h_i^2/8\) in the same values,
or \(h_i^2\) for parallels. Taking \(\delta<1/4\) suffices.
Zero reference length gives zero shift, and a coincident apex
is a single site.

For a pure strip the grids of Lemma~\ref{lem:variable-grid} give
\begin{equation}\label{eq:line-options}
 B=O\left(1+\min\left\{\sqrt a,\,
           (w/R)\sqrt{ea},\, (W/R)(w/R)e\right\}\right).
\end{equation}
Here are the changes for parallel sides and possible zero radii.
Work in pitch units \(x=t/w\). For wedge steps put
\(a_i=1-\cos\theta_i\), \(s_i(x)=\rho_i(wx)/w\), and for parallel
steps put \(c_i=h_i^2/(2w^2)\). Use
\[
 \mathcal E(x)=\sum_{\rm wedge} a_i s_i(x)^2+\sum_{\rm parallel}c_i,
 \qquad H(x)=\sum_{\rm wedge}a_i s_i(x).
\]
Then \(\mathcal E_*=\min\mathcal E=E/(2w^2)\),
\(\mathcal E''=2A\), \(|\mathcal E'|\le2H\) and \(|H'|\le A\).
These are the same estimates used to count the variable grid.

For the move from \(z\) to \(z-1\), use zero linear share and
quadratic share \(c_i\) before normalization on each parallel step.
If \(m_i=\min_{[z-1,z]}s_i\) on wedge steps, the linear denominator
is at least \(H(z)-A\). The square root of the quadratic denominator
\(\sum_{\rm wedge}a_i m_i^2+\sum_{\rm parallel}c_i\)
is at least \(\sqrt{\mathcal E(z)}-\sqrt A\) by the triangle
inequality. Thus in the quadratic case of the lemma the denominator
exceeds \(.99\mathcal E(z)\), while an intruded gap has length at
most \(\mathcal E(z)/2\). The negative product for a parallel step
is then at most \(c_i/1.98\), strictly below the available \(2c_i\).
In the linear case the parallel step simply copies its marks.
A wedge with \(m_i=0\) receives no share, and a mark at the apex
itself cannot be strictly between two nonnegative radii. The
opposite-leg test is strict for every other distinct site.

Splitting off unit strips from both ends raises the remaining wedge
radii by the same lower bounds as in Lemma~\ref{lem:variable-grid},
and the parallel constants can only increase the energy. Hence
the grid bound there holds with \(W/w\) in place of \(N\) and
\(\mathcal E_*+A\) in place of the augmented energy in pitch units.
Using \(\mathcal E_*=R^2/(2ew^2)\) gives \eqref{eq:line-options}.
We may instead split the entire width into \(W/w\) simple strips.

\paragraph{Charging the cost to intersections.}
Put a unit mass at the intersection of every nonparallel pair of
the \(M\) lines, with multiplicity, even outside the polygon.
Write \(y=p_0\) on the minimizing path. Use Lemma~\ref{lem:mass}
to put \(B(y,KR)\) in a square \(Q\) of side \(R_Q\asymp KR\)
for a large absolute \(K\). Let \(o\) be the point obtained by
following the heaviest child in \(Q\), and put
\[
 D_Q=\sum_{v\in Q}\frac{|v-o|}{R_Q},\qquad U=\min(1,W/R).
\]
We show that \(Q\) is occupied and that we can take
\begin{equation}\label{eq:line-cost}
 B=O(1+U\sqrt{D_Q}).
\end{equation}

Rescale to \(R=1\) and write \(z_i=(p_i-o)\cdot n_i\) and
\(b=\sum_{i=0}^k|z_i|\). Two crossed lines making an angle with
sine at least \(\kappa>0\) meet within \(1+2/\kappa\) of \(y\),
by projecting the distance between their crossing points.
Take \(K\) large enough for \(\kappa=.001\). Each crossed line
has a companion within \(\pi/4\) of perpendicular by the angular
span and the step bound, proving occupancy. For small \(A\),
an interval of fixed length around the perpendicular modulo \(\pi\)
must be traversed at least on one side. Since
\(\sum\theta_i^2\lesssim A\), Cauchy's inequality gives
\(\gtrsim a\) such visits. Each line occurs at most three times, so each line pair is charged
a bounded number of times, with separate units of mass for concurrent
pairs. The distance from the intersection to \(o\) is at least
\(|z_i|\) for either incident line. Consequently
\begin{equation}\label{eq:line-transverse}
 D_Q\gtrsim b\max(1,a).
\end{equation}
If \(|o-y|>10\), the nearly perpendicular companions already
give \(D_Q\gtrsim k\), since their intersections lie within
\(4\) of \(y\).

Now assume \(|o-y|\le10\), so \(|z_i|\le11\).
Subtracting squared distances from \(o\) to the two expressions
\(p_i+r_i n_i=p_{i+1}-r_i n_{i+1}\) gives
\[
 |p_{i+1}-o|^2-|p_i-o|^2=2r_i(z_i+z_{i+1}).
\]
Since \(r_i\le h_i\), total variation is \(O(\sqrt{b/e})\).
For large \(e\) and \(b<c_1e\), with \(c_1\) sufficiently small,
we claim
\begin{equation}\label{eq:line-radial}
 D_Q\gtrsim eb .
\end{equation}
Fix any crossed line with normal $n$. Some crossing satisfies
$|(p_i-o)\cdot n|\ge .1$. Indeed the radii $|p_i-o|$ lie between
$.4$ and $11$ and differ by less than $.01$, by the variation
bound and diameter one. In a strip $|(p_i-o)\cdot n|<.1$ their
projections along the line would thus have absolute values differing
by at most $.11$, all above $.3$. Their signs could not change since
$h_i\le1/\sqrt e$. This contradicts diameter one.

From this crossing follow the path in either direction that permits
travel of length $.04$ (some crossing is at distance at least $.5$).
The chords used have starting points with $|(p_i-o)\cdot n|\ge .05$,
even when followed backwards, since $h_i<.01$. There are
$\gtrsim e$ such indices by $\sum h_i^2=1/e$. At most $100b$ have
$|z_i|>.01$. Taking $c_1$ small leaves $\gtrsim e$ lines with
$.05\le |z_i|+11\sin\angle(n,n_i)$ and $|z_i|\le.01$,
so $\sin\angle(n,n_i)>.001$. Summing over intersections as in \eqref{eq:line-transverse}
proves \eqref{eq:line-radial}.

Put $q_i=(p_i-o)\cdot u_i$. For $b<c_1$ and large $e$ we have
$|q_i|>.3$ and $w\lesssim\sqrt{b/e}$. Indeed $q_i$ have constant
sign since $u_i\cdot u_{i+1}>0$ and
$|q_i u_i-q_{i+1}u_{i+1}|\le h_i+b<.3$.
Thus \(|q_k^2-q_0^2|\ge .6w\) and \(z_k=z_0\), so the variation
bound applies. For any \(e\), writing \(\delta_i\) for the signed
turn, \eqref{eq:line-chord} gives
\[
 q_{i+1}-q_i=\tan(\delta_i/2)(z_i+z_{i+1}),\qquad
 w\lesssim\sqrt{b/a}.
\]
The identity follows by taking components in the frame \(u_i,n_i\),
and the inequality by Cauchy's inequality using \(|z_i|\le11\).

For \(W<1\) both types admit \(B=O(1+U\sqrt e)\).
In the pure case split if \(w\ge1/\sqrt e\), and otherwise
use the last option in \eqref{eq:line-options}.
This proves \eqref{eq:line-cost} unless \(e\) is large,
\(|o-y|\le10\) and \(b<c_1\), by \eqref{eq:line-transverse}
and \eqref{eq:line-radial}. In this case \(W\le w\) gives
\(U\sqrt e=O(\sqrt b)\) for simple strips. For pure strips use
\(Uwe\lesssim U\sqrt{eb}\). If \(W\ge1\) a simple strip has
\(W=w=1\) and the same argument applies. For a wide pure strip
use \(\sqrt a\) when \(|o-y|>10\) or \(b\ge c_1\), and otherwise
\(w\sqrt{ea}\lesssim\sqrt{eb}\), bounded for bounded \(e\)
and controlled by \eqref{eq:line-radial} for large \(e\).
This proves \eqref{eq:line-cost}.

\paragraph{Summation and assembly.}
Restore the scale \(R\). For a fixed \(Q\), the sum of \(U\)
is bounded. Indeed a one-sided parameter interval of width
\(\min(W,R)/4\) from each minimizing path keeps the diameter
at least \(R/2\) by unit transverse speed. In a step the area
swept per unit parameter is \(h_i(t)\cos(\theta_i/2)\), by
projecting the endpoint velocity perpendicular to the chord.
Thus the disjoint sweeps in \(Q\) have area \(\gtrsim R^2U\)
each. Moreover
\[
 \sum_Q \min(D_Q,\sqrt{D_Q})=O(M^2).
\]
Indeed $D_Q\le\sqrt2 M_Q$ for the intersection mass $M_Q$.
By Lemma~\ref{lem:discount} with total mass $O(M^2)$, the squares
with $D_Q\ge2^j$ number $O(2^{-j}M^2)$ (take the lemma's threshold
$2^{j-1}$). Sum the square roots in dyadic ranges $j\ge0$ and
use the lemma at threshold $1$ for $D_Q<1$.
Hence the total cost in \eqref{eq:line-cost} is $O(T)$, since
$D_Q<1$ costs only a constant per strip. Apply the same estimate
in a separate pass to the \(O(T)\) simple strips split off,
whose open sweeps are disjoint.

Install the \(N\) prescribed marks and polygon vertices, all
junctions and contacts, the two boundary paths of each strip and
all compulsory end values. The input, junctions and contacts cost \(O(T)\) incidences
in total, counting a prescribed point inside a wall once per bank
and charging multiplicity at junctions to their degrees. Internal
boundary paths already have both partners. Each regular end value
has at most two neighbouring intervals per bank. Thus only \(O(T)\)
incidences can need an exterior transfer. Copy each missing partner
until a stop, a literal period or a selected section. First entry into an open
strip must be at a free end by uniqueness of the preceding transfer.
Thus \(O(T)\) exterior paths of \(O(M+1)\) steps supply at most
\(O(T)\) further end requests. Read shared lists before filling
the strips. An exterior gap cannot receive an intruder from an
interior transfer, since the entire matched interval is reserved
on both legs and both its endpoints are installed. All other
exterior transfers are exact. The paired-side test now proves
strictness, at total size \(O((M+1)T)\).
\end{proof}

\subsection{From lines to segments}

\begin{proof}[Proof of Theorem~\ref{thm:lines}]
In the convex hull take the distinct interior supports of the
prescribed segments. Mark crossings, polygon vertices and all inputs
on these walls or the boundary. A point inside a cell lies in the closed diameter
disks of at most four boundary gaps, since each subtends at least
$\pi/2$ and the angles sum to $2\pi$. Add its orthogonal projection
to each such gap. Marking the projection prevents any subsequent subgap
from straddling the projection, giving strict clearance. Subdisks
of safe gaps stay safe.

Apply Proposition~\ref{prop:line-marking} with $N=O(n)$ and
$M\le m$. Only inputs and their projections count towards $N$
beyond the polygon vertices. After including all interior inputs in each cell's
Delaunay triangulation the diameter planes still support strictly
off the gaps, hence globally by the polygonal version of Lemma~\ref{lem:lift}. Deleting
any added marks off the selected segments preserves the witnesses
on them, proving both upper bounds and the subfamily assertion.

The input supplies $n$ vertices. For $1\le m\le n/4$ the horizontal
example in the introduction gives $\Omega(mn)$ vertices using $m$
edges at distinct heights in $(0,n^{-6})$, the four corners and
$\Theta(n)$ axis points at spacing $1/n$.

For the cubic bound use just two families. Set
$t=\lfloor\sqrt m/10\rfloor$, $q=t^2$, $L=q^5$, $\beta=q^{-10}$
for large $m$. In coordinates $(x,Y)=(x,y/\beta)$ start with
\[
 Y=x-j/q,\qquad Y=k/q^2,\qquad 0\le j,k<q .
\]
Split each index into two base-$t$ digits, writing each line as
$Y=sx+A+B$ with $A,B$ each using one digit and $|A|,|B|\le1$.
Replace it on $[-L,L]$ by $Y=sx+(1-x/L)A+(1+x/L)B$.
Each endpoint uses only one digit. Thus $4t+4\le n$ points,
including the four corners, suffice for $2q\le m$ segments.
The coordinates use $O(\log m)$ bits before padding.

The $q^2$ crossings at $x=(j/q+k/q^2)/(1+O(1/L))$ lie in
$[-1,1]^2$ in the original coordinates. The unperturbed abscissae are consecutive multiples of
$1/q^2$, so the horizontal separation remains at least $1/(2q^2)$.
On $|x|\le2$ the second family stays disjoint since the perturbation
in $Y$ is at most $4/L$. Each crossing is a vertex on one of these segments.
Project it vertically onto the other $q-1$ segments of the second
family. Each projection moves by at most $\beta$, so by
\eqref{eq:transfer} its segment has a vertex within
$\sqrt{10\beta}<1/(4q^2)$ of the projection. These neighbourhoods are disjoint across abscissae,
and the segments stay separate there. The resulting $q^3$ vertices give $\Omega(m^3)$, absorbing $mn$ for $m>n/4$.
The input covers bounded cases. Requiring all pairs gives the sixth power.
\end{proof}


\begin{thebibliography}{9}
\bibitem{Al}
G. Aloupis, H. P\'erez-Ros\'es, G. Pineda-Villavicencio, P. Taslakian
and D. Trinchet, Fitting Voronoi diagrams to planar tesselations,
\href{https://arxiv.org/abs/1308.5550v1}{arXiv:1308.5550v1}, 2013.
\bibitem{Hand}
M. Bern, J. R. Shewchuk and N. Amenta,
\href{https://www.csun.edu/~ctoth/Handbook/chap29.pdf}{Triangulations and mesh generation},
in \emph{Handbook of Discrete and Computational Geometry}, 3rd ed.,
J. E. Goodman, J. O'Rourke and C. D. T\'oth (eds.), CRC Press,
2017, Chapter 29, pp.~763--785.
\bibitem{B}
C. J. Bishop,
\href{https://doi.org/10.1007/s00454-016-9772-8}{Nonobtuse triangulations of PSLGs},
\emph{Discrete Comput. Geom.} \textbf{56} (2016), 43--92.
\bibitem{plans}
C. J. Bishop, \href{https://www.math.stonybrook.edu/~bishop/vita/plans.pdf}{Research plans},
pp.~7--8, Conjectures 12--14, accessed 23 December 2026.
\bibitem{ET}
H. Edelsbrunner and T. S. Tan,
\href{https://doi.org/10.1007/BF02573974}{An upper bound for conforming Delaunay triangulations},
\emph{Discrete Comput. Geom.} \textbf{10} (1993), 197--213.
\end{thebibliography}
\end{document}